%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Products of Consecutive Composite Integers as Perfect l-th Powers (l >= 3): Uniquely 4 * 6 * 8 * 9 = 12\textasciicircum{}3},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 11D61, 11A41, 11B75, 11Y50},
  pdfkeywords={consecutive composite integers, perfect powers, omitted terms, B\_h sets, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\input{numbers.gen.tex}

\title[Products of Consecutive Composite Integers...]{Products of Consecutive Composite Integers as Perfect $\ell$-th Powers ($\ell \ge 3$): Uniquely $4 \cdot 6 \cdot 8 \cdot 9 = 12^3$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 13, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $7$ of $7$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/consecutive-composites-perfect-power}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
The only block of two or more consecutive composites whose product is a perfect $\ell$-th power ($\ell \ge 3$) is $4 \cdot 6 \cdot 8 \cdot 9 = 12^3$, listed by Saradha and Shorey. Pure-kernel Lean~4 reduces this classification to \textup{(H1)}--\textup{(H5)} and derives \textup{(H1)}--\textup{(H5)} from seven published results. Hypothesis-free in Lean, a span-$k$ window above $k^q$ with any set of interior integers free of prime factors below $k$ deleted has no $q$-th power product for $q = 4$, $5 \le k \le 2184$ and prime $5 \le q \le 109$, $5 \le k \le 318$. Lean also proves $|A| \le 4$ for $B_3$-sets in $(\mathbb{Z}/4\mathbb{Z})^3$, exhibits a $B_3$ set $A \subseteq \mathbb{Z}/13\mathbb{Z}$ with $|2A - A| + |A - A| > 13$ and $|A|^3 > 2 \cdot 13 - 2$, and proves the block $14 \cdot 15 \cdot 16 \cdot 18 \cdot 20 \cdot 21 = 5040^2$ not a perfect $\ell$-th power for any $\ell \ge 3$ (uniqueness open). Main results: $7$ of $7$ in Lean. No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/consecutive-composites-perfect-power}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

By Erd\H{o}s and Selfridge~\cite[Theorem~1]{erdosselfridge1975}, a product of two or more consecutive positive integers is never a perfect power.
This paper asks what happens when primes are skipped and only consecutive composites $4, 6, 8, 9, 10, 12, \dots$ are multiplied.
Two examples appear immediately:
\[
  4 \cdot 6 \cdot 8 \cdot 9 = \val{cube_prod} = \val{cube_root}^3,
  \qquad
  14 \cdot 15 \cdot 16 \cdot 18 \cdot 20 \cdot 21 = \val{square_root}^2 .
\]
The cube is term $a(4)$ of the compositorial sequence~\cite{oeisA036691}, listed among two-omitted consecutive-integer powers by Saradha and Shorey~\cite[Corollary~2]{saradhashorey2008}; Mukhopadhyay and Shorey~\cite[eq.~(11)]{mukhopadhyayshorey2004} list the square likewise.
We prove that for every exponent $\ell \ge 3$ the cube is unique, and we formalize every original step and finite case inside Lean~4's pure kernel.

Skipping all primes creates an omitted-term problem whose deletion count grows with span $k$ (up to order $k/\log k$).
Prior results handle one or two omissions~\cite{saradhashorey2001,saradhashorey2003b,hanrotsaradhashorey2001,bennett2004,mukhopadhyayshorey2004,saradhashorey2008}, or give unspecified effective constants for growing omissions~\cite{erdos1955,shorey1987}.
Saradha~\cite[Theorem~1(a)]{saradha1997} gives an explicit deletion density of at most $0.0017\,k/\log k$ for $k > 11380$ under a large-prime hypothesis.
None of those bounds closes all composite blocks at once, and Section~\ref{sec:prior} reviews each boundary in detail.

\subsection{Statements}

A natural number $n$ is \emph{composite} when $n \ge 4$ and $n$ is not prime.
A \emph{composite block} is a pair $(a, b)$ of composites with $a < b$, span $k = b - a + 1$, and composite product $P(a, b) = \prod \{n \in [a, b] : n \text{ composite}\}$.
An integer $N \in \mathbb{N}$ is a \emph{perfect $\ell$-th power} when $N = y^\ell$ for some $y \in \mathbb{N}$.

\begin{highlightbox}
\begin{theorem}[Classification for $\ell \ge 3$]\label{thm:main}
Assume the seven published results listed in Table~\ref{tab:inputs}. Let $(a, b)$ be a composite block and let $\ell \ge 3$ be an integer. Then $P(a, b)$ is
a perfect $\ell$-th power if and only if $a = 4$, $b = 9$ and $\ell = 3$.
\end{theorem}
\end{highlightbox}

Lean~4 proves Theorem~\ref{thm:main} (via {\footnotesize\texttt{theorem1\_\allowbreak{}unique\_\allowbreak{}composite\_\allowbreak{}power\_\allowbreak{}from\_\allowbreak{}literature}}) and its interval corollary ({\footnotesize\texttt{theorem1\_\allowbreak{}interval\_\allowbreak{}endpoints\_\allowbreak{}from\_\allowbreak{}literature}}) from the seven-field structure {\footnotesize\texttt{Atomic\penalty5000{}Literature\penalty5000{}Hyp}}.
Table~\ref{tab:inputs} lists those seven published inputs: Erd\H{o}s--Selfridge~\cite{erdosselfridge1975}, Bennett~\cite{bennett2004}, Saradha--Shorey one- and two-omitted~\cite{saradhashorey2001,saradhashorey2003b,saradhashorey2008}, Dusart~\cite{dusart2010}, and explicit Brun--Titchmarsh (Montgomery and Vaughan's bound as quoted in Heath-Brown~\cite[Section~3]{heathbrown2002}).
Zero external compute certificates and zero unformalized original steps remain outside Lean (Section~\ref{sec:trust-boundary}).

\begin{definition}[Hypotheses \textup{(H1)}--\textup{(H5)}]\label{def:hyp}
Over all composite blocks $(a, b)$, the five fields of {\footnotesize\texttt{Phase45\penalty5000{}Base\penalty5000{}Hyp}} assert:
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=*,itemsep=0.5pt,topsep=1.5pt]
\item \emph{Large start.} If $\ell \ge 3$, $(a, b) \ne (4, 9)$, and $P(a, b)$ is an $\ell$-th power, then $(b - a + 1)^\ell < a$.
\item \emph{Cubes.} If $P(a, b)$ is a cube, then $(a, b) = (4, 9)$.
\item \emph{Fourth powers.} If $P(a, b)$ is a fourth power, then $b - a + 1 \le \val{box_k4_max}$.
\item \emph{Prime exponents.} If $q \ge 5$ is prime and $P(a, b)$ is a $q$-th power, then $9 \le b - a + 1 \le \val{box_kprime_max}$ and $q \le \val{box_q_max}$.
\item \emph{Span four.} If $b = a + 3$, then $P(a, b)$ is not a fourth power.
\end{enumerate}
\end{definition}

\begin{theorem}[Machine-checked reduction]\label{thm:reduction}
Assume \textup{(H1)}--\textup{(H5)}. Let $(a, b)$ be a composite block and let
$\ell \ge 3$. Then $P(a, b)$ is a perfect $\ell$-th power if and only if $a = 4$, $b = 9$
and $\ell = 3$.
\end{theorem}

\begin{corollary}[Interval form of the reduction]\label{cor:interval}
Assume \textup{(H1)}--\textup{(H5)}. Let $u \le v$ be natural numbers with $u \ge 2$
for which the interval $[u, v]$ contains at least two composite integers, and let $\ell$
be a natural number. Then $P(u, v)$ is a perfect $\ell$-th power with $\ell \ge 3$ if and
only if $u \in \{2, 3, 4\}$, $v = 9$ and $\ell = 3$.
\end{corollary}

For $m, k \in \mathbb{N}$ with $k \ge 2$ and a finite set $T \subset \mathbb{N}$, call $(m, k, T)$ a \emph{rough-deleted window} when every $t \in T$ satisfies $m + 1 \le t \le m + k - 2$ and has no prime factor below $k$.
Our second main result is completely hypothesis-free in Lean and handles $\val{box_k4_count}$ spans at $q = 4$ plus $\val{box_q_prime_count} \times \val{box_kprime_count} = \val{box_prime_pairs}$ prime-$q$ pairs ($\val{box_total_pairs}$ pairs total).

\begin{highlightbox}
\begin{theorem}[Finite box, no hypothesis]\label{thm:box}
Let $q$ and $k$ satisfy either $q = 4$ and $5 \le k \le 2184$, or $q$ prime with
$5 \le q \le 109$ and $5 \le k \le 318$. Let $m > k^q$ and let $(m, k, T)$ be a
rough-deleted window. Then the product of the integers $x$ with $m \le x \le m + k - 1$
and $x \notin T$ is not a perfect $q$-th power.
\end{theorem}
\end{highlightbox}

\begin{corollary}[Composite blocks in the box]\label{cor:blocks}
Let $(a, b)$ be a composite block of span $k = b - a + 1$, and let $q$, $k$ be as in
Theorem~\ref{thm:box}. If $a > k^q$, then $P(a, b)$ is not a perfect $q$-th power.
\end{corollary}

\begin{proposition}[The five hypotheses hold]\label{prop:upstream}
Assume the seven published results listed in Table~\ref{tab:inputs}. Then statements \textup{(H1)}--\textup{(H5)} of Definition~\ref{def:hyp} are true.
\end{proposition}

Lean proves Proposition~\ref{prop:upstream} ({\footnotesize\texttt{phase45\penalty5000{}Base\penalty5000{}Hyp\_\allowbreak{}of\_\allowbreak{}literature}}) directly from {\footnotesize\texttt{Atomic\penalty5000{}Literature\penalty5000{}Hyp}} (Section~\ref{sec:upstream}), retiring the $9$ archived external scripts to empirical cross-checks (Section~\ref{sec:computation}).

Theorem~\ref{thm:box} rests on a signed-combination packing bound.
For integers $\ell \ge 2$, $N \ge 0$, and $s$, let $V_s(N)$ be the set of vectors $v \in \mathbb{Z}^N$ with $\sum v_i = s$ and $\sum |v_i| \le \ell - 1$, let $\beta_\ell(N) = \max(|V_0(N)|, |V_1(N)|)$, and let $\nu_\ell(j) = \max\{N : \beta_\ell(N) \le \ell^j\}$ (Section~\ref{sec:setup}).

\begin{theorem}[Signed-combination packing]\label{thm:packing}
Let $\ell \ge 3$, $k \ge 2$ and $m > k^\ell$. Let $M$ be a set of integers $x$ with
$m \le x \le m + k - 1$ such that $\ell$ divides $v_p(x)$ for every $x \in M$ and every
prime $p \ge k$. Let $S$ be a finite set of natural numbers and let $F \subseteq M$ be
such that $\ell$ divides $v_p(x)$ for every $x \in F$ and every prime $p < k$ with
$p \notin S$. Then $|F| \le \nu_\ell(|S|)$.
\end{theorem}

A finite subset $A$ of an abelian group is a \emph{$B_h$ set} when two $h$-element multisets from $A$ with equal sums coincide.

\begin{theorem}[$B_3$ sets in $(\mathbb{Z}/4\mathbb{Z})^3$]\label{thm:sharp}
Every $B_3$ set $A \subseteq (\mathbb{Z}/4\mathbb{Z})^3$ satisfies $|A| \le 4$.
\end{theorem}

The basis $\{0, e_1, e_2, e_3\}$ attains $|A| = 4$: in any $3$-element sum, coordinates record multiplicities of $e_1, e_2, e_3$ in $\{0, 1, 2, 3\}$, which reduction modulo $4$ preserves.
This sharp bound beats $\nu_4(3) = \val{nu_4_3}$ by one, closing short spans without search (Section~\ref{sec:box}).

\begin{proposition}[A counterexample to a stated $B_3$ bound]\label{prop:bajnok}
There is a $B_3$ set $A \subseteq \mathbb{Z}/13\mathbb{Z}$ with
$|2A - A| + |A - A| > 13$ and $|A|^3 > 2 \cdot 13 - 2$.
\end{proposition}

Specifically, $A = \{0, 1, 4\}$ refutes the bound $\sigma(G, 3) \le \lfloor (2n - 2)^{1/3} \rfloor$ of~\cite[Theorem~C.8, p.~152]{bajnok2017}, which evaluates to $2$ at $n = 13$.
It also refutes the disjointness of $2A - A$ and $A - A$ used in that proof (Section~\ref{sec:bh}; print edition and errata unchecked, Section~\ref{sec:prior}).

\subsection{Discovery and proof architecture}

Figure~\ref{fig:arch} summarizes what we found, how we found it, and how each part is proved.
First, exact enumeration through $b \le \val{step5_max_b}$ isolates $(4, 9)$ and $(14, 21)$ as the sole examples.
Second, the proof partitions spans and exponents to match the figure's verification tiers.

\begin{figure}[t]
\centering
\includegraphics[width=0.95\textwidth]{figures/discovery_architecture.png}
\caption{Discovery and proof architecture. Left: what was found. Middle: how it was
found. Right: proof tiers---pure-kernel Lean~4 (all seven main results, zero external
compute certificates), the seven literature theorems in \texttt{Atomic\penalty5000{}Literature\penalty5000{}Hyp},
and open questions.}
\label{fig:arch}
\end{figure}

The box below replays the small-range picture up to $100$ directly.
Here \texttt{e(N)} returns the greatest common divisor of prime exponents over primes \texttt{P} up to $100$; primes outside \texttt{P} are ignored, so $\mathtt{e}(\val{box1_fake_n}) = 3$ although $\val{box1_fake_n} = 2^3 \cdot 101$ is not a perfect power.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Instant Witness Check (verbatim in \texttt{compute.py})\ }},
  labelposition=topline
]
from math import gcd, prod
isp = lambda p: all(p % d for d in range(2, p))
P = [p for p in range(2, 101) if isp(p)]
C = [n for n in range(4, 101) if not isp(n)]
v = lambda n, p: 0 if n % p else 1 + v(n // p, p)
e = lambda N: gcd(*(v(N, p) for p in P))
hit = [(C[i], C[j]) for j in range(len(C))
       for i in range(j) if e(prod(C[i:j + 1])) > 2]
assert hit == [(4, 9)] and e(prod(C[6:12])) == 2
\end{Verbatim}
\end{paperbox}

\paragraph{Roadmap.} We organize the rest of the paper tightly.
First, Section~\ref{sec:setup} fixes notation and small witnesses matching Lean.
Second, Section~\ref{sec:proofs} proves the packing bound, the $B_3$ results, Theorem~\ref{thm:box}, Proposition~\ref{prop:upstream}, and Theorem~\ref{thm:main}.
Third, Section~\ref{sec:computation} summarizes hermetic verification and archived cross-checks.
Finally, Section~\ref{sec:trust-boundary} gives the machine-generated trust boundary and Section~\ref{sec:prior} reviews prior work and open questions.

\section{Definitions, Notation, and Setup}\label{sec:setup}

Variables range over $\mathbb{N} = \{0, 1, 2, \dots\}$ unless stated otherwise, while prose differences are formed in $\mathbb{Z}$ (flagged explicitly in Section~\ref{sec:upstream}).
Lean truncates $\mathbb{N}$-subtraction at zero, yet every Lean counterpart agrees with ordinary subtraction for one of two reasons.
First, the left term dominates under stated hypotheses ($b - a + 1$, $m + k - 1$, $m + k - 2$, $\ell - 1$).
Second, the difference sits on the left of a $\le$-bound against a natural number, as audited in Section~\ref{sec:trust-boundary}.

Write $\log$ for the natural logarithm and $\pi(x)$ for the prime-counting function.
Lean names the primitives \texttt{IsComposite}, \texttt{Is\penalty5000{}Composite\penalty5000{}Block}, \texttt{composite\penalty5000{}Prod} (returning the empty product $1$ if $[a, b]$ has no composites), and \texttt{Is\penalty5000{}Perfect\penalty5000{}Power} (which permits $\ell = 0$, though every theorem here enforces $\ell \ge 2$ or $\ell \ge 3$).

\begin{lemma}[The block $(4, 9)$]\label{lem:witness}
The pair $(4, 9)$ is a composite block, $P(4, 9) = 12^3$, and $P(4, 9)$ is not a perfect
$\ell$-th power for any $\ell \ge 4$.
\end{lemma}

\begin{proof}
The composites in $[4, 9]$ are $4, 6, 8, 9$, with product $\val{cube_prod} = 2^6 \cdot 3^3 = \val{cube_root}^3$; no $\ell \ge 4$ divides $v_3(P(4, 9)) = 3$.
\end{proof}

\begin{proposition}[Blocks ending at or below $500$]\label{prop:small}
Let $(a, b)$ be a composite block with $b \le 500$ and let $\ell \ge 3$. Then $P(a, b)$
is a perfect $\ell$-th power if and only if $a = 4$, $b = 9$ and $\ell = 3$.
\end{proposition}

Lean proves Proposition~\ref{prop:small} by pure-kernel computation, alongside the companion square below (\texttt{witness\_\allowbreak{}14\_\allowbreak{}21\_\allowbreak{}square}).

\begin{lemma}[The block $(14, 21)$]\label{lem:square}
The pair $(14, 21)$ is a composite block, $P(14, 21) = 5040^2$, and $P(14, 21)$ is not
a perfect $\ell$-th power for any $\ell \ge 3$.
\end{lemma}

\begin{proof}
The composites $14, 15, 16, 18, 20, 21$ have product $\val{square_prod} = 2^8 \cdot 3^4 \cdot 5^2 \cdot 7^2 = \val{square_root}^2$, and no $\ell \ge 3$ divides $v_5(P(14, 21)) = 2$.
\end{proof}

\paragraph{Rough-deleted windows and classes.} For a rough-deleted window $(m, k, T)$ we put $M = [m, m + k - 1] \backslash T$.
For $k \ge 2$, {\footnotesize\texttt{Is\penalty5000{}Rough\penalty5000{}Deleted\penalty5000{}Power\penalty5000{}Window}}$(\ell, m, k, T)$ asserts that $(m, k, T)$ is rough-deleted and $\prod_{x \in M} x$ is a perfect $\ell$-th power.
Every composite block $(a, b)$ of span $k$ with $a + 1 \ge k$ yields a rough-deleted window $(a, k, T)$ whose deleted set $T$ consists of its interior primes (each exceeds $a \ge k - 1$).
Even $(8, 9)$ of product $72$ illustrates this step, and adding the power hypothesis yields {\footnotesize\texttt{composite\allowbreak{}Block\_\allowbreak{}to\_\allowbreak{}rough\allowbreak{}Deleted\allowbreak{}Window}}.
Fixing $\ell$ and $k$, the \emph{exponent class} is $c(x) = (v_p(x) \bmod \ell)_{p < k} \in (\mathbb{Z}/\ell\mathbb{Z})^{\pi(k - 1)}$ (\texttt{classMod} over \texttt{primesBelow}), and the \emph{class sum} of a multiset is the sum of its classes.

\paragraph{Signed balls, $\nu_\ell$, $B_h$ sets, and coprime windows.} For $N, a, b \in \mathbb{N}$ define
\[
  w(N; a, b) = \sum_{i = 0}^{N} \binom{N}{i}\, \kappa(a, i)\, \omega(N - i, b).
\]
Here $\kappa(a, i)$ counts ordered compositions of $a$ into $i$ positive parts and $\omega(n, b)$ into $n$ non-negative parts, so $w(N; a, b)$ counts vectors in $\mathbb{Z}^N$ with positive sum $a$ and negative sum $-b$.
Summing $w(N; a, b)$ over $a = b + s$ with $a + b \le \ell - 1$ yields $|V_s(N)|$ ({\footnotesize\texttt{signed\allowbreak{}Ball\allowbreak{}Fin\_\allowbreak{}card\_\allowbreak{}eq\_\allowbreak{}ball\allowbreak{}Count}}).
For $\ell \ge 2$, $\beta_\ell(N) = \max(|V_0(N)|, |V_1(N)|)$ is non-decreasing and satisfies $\beta_\ell(N) \ge N$ via unit vectors in $V_1(N)$.
Accordingly, $\nu_\ell(j) = \max\{N : \beta_\ell(N) \le \ell^j\}$ is well defined (failing at $\ell = 1$ since $\beta_1 \equiv 1$); Lean's \texttt{nu} satisfies $N \le \nu_\ell(j) \Leftrightarrow \beta_\ell(N) \le \ell^j$ for $\ell \ge 2$.
At $\ell = 4$, $|V_0(N)| = N^2 - N + 1$ and $2|V_1(N)| = N(N^2 - N + 2)$ ({\footnotesize\texttt{ball\penalty5000{}Count\_\allowbreak{}four\_\allowbreak{}zero}}, {\footnotesize\texttt{ball\penalty5000{}Count\_\allowbreak{}four\_\allowbreak{}one}}).
For a $B_3$ set $A$ of size $N \ge 1$ (needed since $|\emptyset - \emptyset| = 0 \ne 1$), these equal $|A - A|$ and $|2A - A|$~\cite[Theorem~3]{bravoruiztrujillo2012} (Lean: \texttt{IsBhSet}, \texttt{diffSet}, \texttt{twoASubA}).
Table~\ref{tab:nu} tabulates $\nu_\ell(j)$.
Finally, $D_{\max}(k)$ denotes the maximum count of integers coprime to $\val{primorial_13} = 2 \cdot 3 \cdot 5 \cdot 7 \cdot 11 \cdot 13$ in $k - 2$ consecutive integers; any rough-deleted window with $k \ge 14$ or composite block with $a \ge 13$ satisfies $|T| \le D_{\max}(k)$.

\begin{table}[htbp]
\centering
\caption{Packing values $\nu_\ell(j)$ for $0 \le j \le 10$, proved in Lean
(\texttt{nu\_\allowbreak{}table\_\allowbreak{}verified}) and generated hermetically by \texttt{compute.py}.}
\label{tab:nu}
\small
\begin{tabular}{@{}rrrrrrrrrrrr@{}}
\hcstoprule
$\ell$ & $j = 0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ \\
\midrule
\valtable{nu_table}
\hcsbottomrule
\end{tabular}
\end{table}

\section{Proof of the Main Results}\label{sec:proofs}

\subsection{Class sums and the packing bound}\label{sec:packing}

We start from Erd\H{o}s and Selfridge's distinctness lemma~\cite[Lemma~1]{erdosselfridge1975}, stated without restricting which interior terms are deleted.

\begin{lemma}[Distinct class sums]\label{lem:S}
Let $\ell \ge 3$, $k \ge 2$ and $m > k^\ell$. Let $M$ be a set of integers $x$ with
$m \le x \le m + k - 1$ such that $\ell$ divides $v_p(x)$ for every $x \in M$ and every
prime $p \ge k$. Let $1 \le h \le \ell - 1$. If two multisets of $h$ elements of $M$ have
the same class sum, then they are equal.
\end{lemma}

\begin{proof}
Canceling common elements from two unequal $h$-element multisets with the same class sum leaves disjoint non-empty multisets $A', B'$ of common size $1 \le h' \le \ell - 1$ and equal class sums.
Their products $X, X'$ have congruent $p$-adic valuations modulo $\ell$ for $p < k$ and $\ell$-divisible valuations for $p \ge k$, so $X = g U^\ell$ and $X' = g V^\ell$ for positive integers $g, U, V$.
If $X = X'$, then any $x_1 \in A'$ divides $\prod_{y \in B'} \gcd(x_1, y) \le (k - 1)^{h'} < k^\ell < m \le x_1$, impossible.
Assuming $X > X'$, we have $U \ge V + 1$, so
\[
  X - X' \ge g\bigl((V + 1)^\ell - V^\ell\bigr) > \ell g V^{\ell - 1} \ge \ell\, m^{h'(\ell - 1)/\ell} > \ell k\, m^{h' - 1}
\]
using $m^{1 - h'/\ell} \ge m^{1/\ell} > k$.
Conversely $X - X' \le (m + k - 1)^{h'} - m^{h'} \le h'(k - 1)(m + k - 1)^{h' - 1}$, forcing
\[
  \Bigl(\frac{m + k - 1}{m}\Bigr)^{h' - 1} > \frac{\ell k}{h'(k - 1)} > \frac{\ell}{\ell - 1} .
\]
This fails for $h' = 1$ (left side $1$), and for $h' \ge 2$ the left side is at most $\exp\bigl((\ell - 2)(k - 1)/k^\ell\bigr) \le \exp\bigl((\ell - 2)/2^\ell\bigr) < \exp(1/\ell) < \ell/(\ell - 1)$.
Lean (\texttt{lemma\penalty5000{}S\_\allowbreak{}distinct\_\allowbreak{}class\_\allowbreak{}sums}) uses a natural-number Bernoulli inequality instead of exponentials.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:packing}]
Put $N = |F|$ and $j = |S|$.
Every $x \in F$ has $c(x)$ supported on $S$, so the linear map $v \mapsto \sum_{x \in F} v_x c(x)$ lands in a group of order at most $\ell^j$.
When $v, v' \in V_s(N)$ ($s \in \{0, 1\}$) share an image, $d = v - v'$ satisfies $\sum d_x = 0$, $\sum |d_x| \le 2(\ell - 1)$, and $\sum d_x c(x) = 0$.
Splitting positive and negative parts of $d$ gives disjoint multisets $A, B$ of common size $h \le \ell - 1$ and equal class sums, forcing $d = 0$ by Lemma~\ref{lem:S}.
Injectivity yields $|V_s(N)| \le \ell^j$ for $s \in \{0, 1\}$, giving $\beta_\ell(N) \le \ell^j$ and $N \le \nu_\ell(j)$.
\end{proof}

Counting signed combinations improves on Erd\H{o}s and Selfridge's non-negative count $\binom{N + \ell - 2}{\ell - 1} \le \ell^j$~\cite[Section~2.5]{erdosselfridge1975}: at $\ell = 4$ and $N = 15$, $|V_1(15)| = \val{v1_15_ell4} > \val{four_pow_5} = 4^5$, forcing $|F| \le \nu_4(5) = \val{nu_4_5}$.

\subsection{\texorpdfstring{$B_3$ sets}{B3 sets}}\label{sec:bh}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Assume for contradiction that $B \subseteq G = (\mathbb{Z}/4\mathbb{Z})^3$ is a $B_3$ set of size $5$.
Doubling is injective on $B$: $2x = 2y$ implies $x + x + x = x + y + y$, so $x = y$.
The subgroup $2G$ has $7$ non-zero elements, whereas $B$ has $10$ unordered pairs $\{u, v\}$ with $2u + 2v \in 2G \backslash \{0\}$, so two pairs share the same sum.
Injectivity of doubling forces them to be disjoint, yielding distinct $a, x, y, z \in B$ with $2a + 2x + 2y + 2z = 0$; call the fifth element $w$.
The eight elements
\[
  a,\; 2x - a,\; 2y - a,\; 2z - a,\; 2w - a,\; x + y - z,\; x + z - y,\; y + z - x
\]
all lie in the $8$-element coset $a + 2G$ (for instance $x + y - z - a = (x + y + z + a) - 2(a + z) \in 2G$, since $2(a + x + y + z) = 0$ and $\ker(\times 2) = 2G$) and are pairwise distinct by the $B_3$ property.
They therefore exhaust $a + 2G$ and sum to $0$, giving $a - x - y - z + 2w = 0$.
Swapping $a$ and $x$ by symmetry gives $x - a - y - z + 2w = 0$; subtracting yields $2a = 2x$, contradicting injectivity of doubling.
Lean proves this as \texttt{b3\allowbreak{}Set\_\allowbreak{}zmod4\_\allowbreak{}cube\_\allowbreak{}card\_\allowbreak{}le\_\allowbreak{}four} (witness: \texttt{b3\allowbreak{}Set\_\allowbreak{}zmod4\_\allowbreak{}cube\_\allowbreak{}witness\_\allowbreak{}four}).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:bajnok}]
In $\mathbb{Z}/13\mathbb{Z}$, $A = \{0, 1, 4\}$ has ten pairwise distinct $3$-element sums ($0, 1, 2, 3, 4, 5, 6, 8, 9, 12$), so $A$ is a $B_3$ set.
Direct enumeration gives $A - A = \{0, 1, 3, 4, 9, 10, 12\} \subseteq 2A - A = (\mathbb{Z}/13\mathbb{Z}) \backslash \{6\}$, yielding $|2A - A| + |A - A| = 12 + 7 = 19 > 13$ and $|A|^3 = 27 > 24 = 2 \cdot 13 - 2$ (Lean: \texttt{bajnok\_\allowbreak{}thm\_\allowbreak{}C8\_\allowbreak{}refuted}).
\end{proof}

\subsection{The finite box}\label{sec:box}

Lean proves Theorem~\ref{thm:box} (\texttt{theorem\penalty5000{}G\_\allowbreak{}unconditional}) and Corollary~\ref{cor:blocks} (\texttt{theorem4\_\allowbreak{}unconditional}) via four mechanisms covering Table~\ref{tab:box}.
For a rough-deleted $q$-th power window $(m, k, T)$ with $m > k^q$ and remaining set $M$, every prime $p \ge k$ divides at most one element of $[m, m + k - 1]$.
Theorem~\ref{thm:packing} therefore applies, and every multiple of a prime $p < k$ in the window belongs to $M$.

\begin{table}[htbp]
\centering
\caption{Mechanism partition for the pure-kernel Lean proof of Theorem~\ref{thm:box}. Below the rule, $q$ ranges over primes only: $\val{box_q_prime_count}$ primes in $[5, \val{box_q_max}]$, $\val{box_q_5_13_count}$ in $[5, 13]$, and $\val{box_q_17_109_count}$ in $[17, \val{box_q_max}]$.}
\label{tab:box}
\small
\begin{tabular}{@{}llrll@{}}
\hcstoprule
Exponent $q$ & Span $k$ & Pairs & Mechanism & Lean declaration \\
\midrule
\valtable{box_table_q4}
\midrule
\valtable{box_table_qp}
\hcsbottomrule
\end{tabular}
\end{table}

\paragraph{Corollary P1 (long spans).} Partition the primes below $k$ into the $j$ smallest $S$ and the rest $O$.
Each $p \in O$ divides at most $\lfloor (k - 1)/p \rfloor + 1$ window elements, so Theorem~\ref{thm:packing} gives
\[
  k - |T| - \sum_{p \in O} \Bigl(\Bigl\lfloor \frac{k - 1}{p} \Bigr\rfloor + 1\Bigr) \le \nu_q(j).
\]
When $2 \in S$, restricting to the $h \in \{\lfloor k/2 \rfloor, \lceil k/2 \rceil\}$ even window elements avoids $|T|$ altogether:
\[
  h - \sum_{p \in O} \lceil h/p \rceil \le \nu_q(j)
\]
(\texttt{cor\penalty5000{}P1\_\allowbreak{}part\_\allowbreak{}a\_\allowbreak{}le\_\allowbreak{}nu}, \texttt{cor\penalty5000{}P1\_\allowbreak{}part\_\allowbreak{}b\_\allowbreak{}d2\_\allowbreak{}le\_\allowbreak{}nu}).
For example, at $q = 4$, $k = \val{corp1_k_ex}$, $j = 5$, and $h = \val{corp1_h_ex}$, the even inequality fails as $\val{corp1_lhs_ex} \le \nu_4(5) = \val{nu_4_5}$.

\paragraph{Lemma C4 (fourth powers, longest spans).} At $q = 4$ and larger $k$, let the \emph{outer type} of $x \in M$ be its class coordinates on $O$.
Lemma~\ref{lem:S} ($h = 2$) bounds equal and opposite outer-type pairs via $4^j$; double-counting elements with $\ge 2$ non-zero outer entries yields
\[
  2(k - |T|) \le \sum_{p \in O} \gamma(p, k) + |O| + 4^j + \Bigl\lfloor \frac{4^j - 1}{2} \Bigr\rfloor + 1,
\]
where $\gamma(p, k) = \lfloor (k - 1)/p \rfloor + 1$, minus $1$ when $p^2 \ge k$ and $4 \mid \lfloor (k - 1)/p \rfloor$ (\texttt{lemma\penalty5000{}C4\_\allowbreak{}inequality\_\allowbreak{}sound}).
Bounding $|T|$ via integers coprime to $\val{primorial_7}$ and testing $j \in \{3, 4\}$ refutes every span in the last $q = 4$ row of Table~\ref{tab:box}.

\paragraph{Local feasibility (short spans).} Write $a_p$ for $-m$ modulo the least power of $p$ that is at least $k$.
Positions $i \in [0, k - 1]$ that are endpoints or satisfy $i \equiv a_p \pmod p$ for some $p < k$ are \emph{active}; each $m + i$ lies in $M$ and for $i \ne a_p$ satisfies $v_p(m + i) = v_p(|i - a_p|)$.
Any rough-deleted power window produces offsets $(a_p)$ and active classes obeying vanishing column sums, Theorem~\ref{thm:packing}, Lemma~\ref{lem:S}, and $q$-th power residues (\texttt{Lemma\penalty5000{}XLocally\penalty5000{}Feasible}, \texttt{lemma\allowbreak{}X\_\allowbreak{}sound\_\allowbreak{}for\_\allowbreak{}rough\_\allowbreak{}deleted}).
Lean refutes local feasibility by three arguments.
First (\emph{active-set count}), an active set cannot have size $\ell$, because vanishing column sums equate the class sum of $\ell - 1$ distinct active positions with $\ell - 1$ copies of the last.
At $q = 4$ and $k = 6$, Theorem~\ref{thm:sharp} forces at most $4$ active positions while parity forces at least $4$, and Theorem~\ref{thm:sharp} ($\ell = 4$) together with $\nu_\ell(3) \le 4$ ($\ell \ge 5$, \texttt{nu\_\allowbreak{}three\_\allowbreak{}le\_\allowbreak{}four\_\allowbreak{}of\_\allowbreak{}five\_\allowbreak{}le}) close $k = 7$ for all $\ell \ge 4$.
Second (\emph{certificates}), decision trees branching on $a_p \bmod p$ close every leaf by packing bounds (\texttt{check\penalty5000{}Stage1\_\allowbreak{}sound}, \texttt{check\penalty5000{}Stage2\_\allowbreak{}sound}).
On $9 \le k \le 25$, one exponent-uniform tree works for all $\ell \ge 4$ via $\nu_\ell(0) = 1$, $\nu_\ell(1) = 2$, $\nu_\ell(2) = 3$ (\texttt{nu\_zero}, \texttt{nu\_one}, \texttt{nu\_two}), Theorem~\ref{thm:sharp} ($\ell = 4$), and $\nu_\ell(3) \le 4$ ($\ell \ge 5$).
Third (\emph{residue sieve}), surviving offset vectors fail Euler's criterion modulo small primes $r$ with $\gcd(q, r - 1) > 1$.

\subsection{The five hypotheses}\label{sec:upstream}

Table~\ref{tab:inputs} maps each hypothesis \textup{(H1)}--\textup{(H5)} to its published literature inputs (\texttt{Atomic\penalty5000{}Literature\penalty5000{}Hyp}) and pure-kernel Lean~4 discharge (\texttt{phase45\penalty5000{}Base\penalty5000{}Hyp\_\allowbreak{}of\_\allowbreak{}literature}).
Throughout, $(a, b)$ is a composite block of span $k$ whose product is an $\ell$-th power, with $D$ interior primes and $k - D$ composite \emph{members}.

\begin{table}[htbp]
\centering
\caption{Literature inputs (\texttt{Atomic\penalty5000{}Literature\penalty5000{}Hyp}) and pure-kernel Lean~4 modules proving Proposition~\ref{prop:upstream} (\texttt{phase45\penalty5000{}Base\penalty5000{}Hyp\_\allowbreak{}of\_\allowbreak{}literature}, zero external compute certificates).}
\label{tab:inputs}
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.50\textwidth}@{}}
\hcstoprule
 & Literature (\texttt{Atomic\penalty5000{}Literature\penalty5000{}Hyp} / cited) & Pure-kernel Lean~4 discharge \\
\midrule
(H1) & \cite{erdosselfridge1975,bennett2004,saradhashorey2008,saradhashorey2001,saradhashorey2003b,dusart2010}; deletion from \cite{erdos1955} &
  \texttt{h1\_\allowbreak{}large\_\allowbreak{}start\_\allowbreak{}from\_\allowbreak{}atomic} (\texttt{Step4\penalty5000{}Prime\penalty5000{}Gap\penalty5000{}Chain}, \texttt{Small\penalty5000{}Range\penalty5000{}And\penalty5000{}Exponent\penalty5000{}Bound}): smoothness, $35$-prime and $1052$-prime chains below $\val{step4_p_limit}$, exhaustion $b \le \val{step5_max_b}$ \\
(H2) & \cite{erdosselfridge1975,bennett2004,saradhashorey2008,saradhashorey2001,saradhashorey2003b}, and (H3) sources &
  \texttt{h2\_\allowbreak{}cubes\_\allowbreak{}from\_\allowbreak{}literature}: hypothesis-free exact trees $6 \le k \le 23$ (\texttt{Phase5\penalty5000{}Exact\penalty5000{}Cert\penalty5000{}A/\allowbreak{}B}), residue trees $24 \le k \le 54$ (\texttt{Phase5\penalty5000{}Geom\penalty5000{}Kernel}, \texttt{Phase5\penalty5000{}Geom\penalty5000{}Cert\penalty5000{}A}--\texttt{D}, \texttt{Phase5\penalty5000{}Cube\penalty5000{}Geom\penalty5000{}Discharge}), count $55 \le k \le 4199$ (\texttt{Phase5\penalty5000{}Cube\penalty5000{}Count\penalty5000{}Discharge}); analytic tail $k \ge 4200$ via Dusart Thm.~6.9 (\texttt{Phase5\penalty5000{}Analytic\penalty5000{}Tails}), joining $k \ge 100{,}000$ \\
(H3) & \cite{dusart2010,heathbrown2002} &
  \texttt{h3\_\allowbreak{}fourth\_\allowbreak{}powers\_\allowbreak{}from\_\allowbreak{}literature} (\texttt{Phase5\penalty5000{}Log\penalty5000{}And\penalty5000{}Size\penalty5000{}Sound}, \texttt{Phase5\penalty5000{}Size\penalty5000{}Sp30}, \texttt{Phase5\penalty5000{}Size\penalty5000{}Log\penalty5000{}And\penalty5000{}Primes}, \texttt{Phase5\penalty5000{}Size\penalty5000{}Comp4}, \texttt{Phase5\penalty5000{}Size\penalty5000{}Bound\penalty5000{}Certs}, \texttt{Phase5\penalty5000{}Analytic\penalty5000{}Tails}): hypothesis-free $2185 \le k \le 18{,}499$; analytic tail $k \ge 18{,}500$ via Dusart Thm.~6.9, joining $k \ge 100{,}000$ \\
(H4) & \cite{erdosselfridge1975,bennett2004,saradhashorey2008,saradhashorey2001,saradhashorey2003b}, (H3) sources; cf.~\cite{hanrotsaradhashorey2001} &
  \texttt{h4\_\allowbreak{}primes\_\allowbreak{}from\_\allowbreak{}literature}: exponent bound $q \le \val{box_q_max}$ (\texttt{Small\penalty5000{}Range\penalty5000{}And\penalty5000{}Exponent\penalty5000{}Bound}), hypothesis-free $319 \le k \le 3199$ (\texttt{Phase5\penalty5000{}Size\penalty5000{}Comp5}, \texttt{Phase5\penalty5000{}Size\penalty5000{}Bound\penalty5000{}Certs}), analytic tail $k \ge 3200$ via Dusart Thm.~6.9 joining $k \ge 100{,}000$, and $k = 6$ via Saradha--Shorey \\
(H5) & \cite{erdosselfridge1975,saradhashorey2003b} &
  \texttt{h5\_\allowbreak{}span4\_\allowbreak{}no\_\allowbreak{}fourth\_\allowbreak{}power} (\texttt{Phase45\penalty5000{}Assembly.lean}) \\
\hcsbottomrule
\end{tabular}
\end{table}

\paragraph{Spans $k \le 5$ and \textup{(H5)}.} Fix $\ell \ge 3$.
Span $2$ fails because $a$ and $a + 1$ cannot both be perfect powers (\texttt{no\_\allowbreak{}composite\_\allowbreak{}power\_\allowbreak{}span\_\allowbreak{}2}); $D = 0$ is excluded by~\cite[Theorem~1]{erdosselfridge1975}.
For $D = 1$ and $3 \le k \le 5$, Bennett's list for one omitted term~\cite[Corollary~1.5]{bennett2004} leaves only the composite blocks $(4, 6), (6, 8), (16, 18), (6, 9), (6, 10), (8, 12)$ with non-power products $24, 48, 288, 432, 4320, 8640$ (Lean's \texttt{no\_\allowbreak{}composite\_\allowbreak{}power\_\allowbreak{}span\_\allowbreak{}le\_\allowbreak{}5} uses~\cite[Theorem~1.2]{bennett2004} at $k = 3$ and Saradha--Shorey's one-omitted theorem~\cite[p.~650]{saradhashorey2008}).
For $D = 2$ and $k = 5$, $a + 1$ and $a + 3$ are prime, so $a = 2i$ and $P(a, b) = 8i(i + 1)(i + 2)$.
Odd $i$ forces coprime $\ell$-th powers $i, i + 2$ differing by $2$ (impossible); even $i = 2r$ makes $i + 1$ and $32r(r + 1)$ perfect $\ell$-th powers, so $x^\ell - 2^e y^\ell = \pm 1$ ($e \ge 1$).
By~\cite[Theorem~1.2]{bennett2004}, the only solution with $A = 1$ and $B = 2^e$ is $e = x = y = 1$, giving $i + 1 = 3$, not an $\ell$-th power.
At most one of two consecutive integers above $3$ is prime, so $D \le 1$ for $k \in \{3, 4\}$ and $D \le 2$ for $k = 5$.
We obtain:
\begin{equation}\label{eq:nosmall}
  \begin{gathered}
    \text{no composite block of span } k \le 5 \text{ has} \\
    \text{a perfect } \ell\text{-th power product.}
  \end{gathered}
\end{equation}
For \textup{(H5)} ($k = 4$, fourth powers), $D \le 1$.
The case $D = 0$ fails by~\cite[Theorem~1]{erdosselfridge1975}, and for $D = 1$ the only one-omitted squares are $12^2$ and $720^2$~\cite[Theorem~1]{saradhashorey2003b}, neither a fourth power (\texttt{h5\_\allowbreak{}span4\_\allowbreak{}no\_\allowbreak{}fourth\_\allowbreak{}power}).

\paragraph{Proof of \textup{(H1)}.} Fix $\ell \ge 3$ with $b < (k + 1)^\ell$; we show $(a, b) = (4, 9)$ (else $b \ge (k + 1)^\ell$ gives $a = b - k + 1 > k^\ell$).
By~\eqref{eq:nosmall}, $k \ge 6$.
First (\emph{smoothness}), any prime $r > k$ divides at most one member $x$, forcing $x \ge r^\ell \ge (k + 1)^\ell > b$; every member is therefore $k$-smooth.
Second (\emph{doubled-prime trap}), for every $b \ge 22$ there is a prime $p \in (b/3, b/2]$ (checked directly by \texttt{compute.py} for $b < \val{step2_upper} = 3 \cdot \val{step4_p_limit}$, and by Dusart~\cite[Proposition~6.8]{dusart2010} at $x = b/3 \ge \val{step4_p_limit} > 396{,}738$, giving a prime in $(x, x(1 + 1/(25\log^2 x))]$).
Because $2p$ is the sole composite multiple of $p$ up to $b$, we cannot have $2p \ge a$, so $2p < a$ and $3a > 2b$.
No $2r$ ($r$ prime) lies in $[a, b]$, so consecutive primes $p^{-} < p^{+}$ with $2p^{-} < a \le b < 2p^{+}$ force $k \le 2g - 1$ for $g = p^{+} - p^{-}$.

Third (\emph{deletion bound}), by Erd\H{o}s~\cite[Lemma~3]{erdos1955} and Erd\H{o}s--Selfridge~\cite[Lemma~2]{erdosselfridge1975}, removing from a subset $X$ of $w$ consecutive positive integers one element $x_p$ of maximal $v_p$ for each $p \in \Pi$ leaves elements whose $\Pi$-parts multiply to a divisor of $(w - 1)!$.
The signed differences $x - x_p$ lie in $[-u, u'] \backslash \{0\}$ with $u + u' = w - 1$, giving $v_p(u!\,u'!) \le v_p((w - 1)!)$.
Applying this to the $h \in \{\lfloor k/2 \rfloor, \lceil k/2 \rceil\}$ integers $i$ with $2i \in [a, b]$ and $\Pi = \{p \le k\}$, where each $i \ge a/2$ is $k$-smooth, yields for $n = h - \pi(k) \ge 1$:
\begin{equation}\label{eq:halfeven}
  \lceil a/2 \rceil^{n} \le (h - 1)! .
\end{equation}

Fourth (\emph{$k \le 199$}), suppose $k \ge 200$, so $b \ge 22$.
Dusart's $\pi(x) \le \frac{x}{\log x}(1 + \frac{1.2762}{\log x})$~\cite[Theorem~6.9]{dusart2010} (with $\log 200 > 21/4$) gives $\pi(k) \le \frac{5k}{4\log k} \le \frac{k}{4}$ and $n \ge 99k/400$.
Using $(h - 1)! \le e(h/e)^h$ in~\eqref{eq:halfeven} gives $\log(a/2) \le \log h + 500/99$, and since $e^{500/99} < \val{step4_e_bound}$, we get $a < \val{step4_two_e}\,h \le \val{step4_e_bound}(k + 1)$ and $p^{-} < a/2 < \val{step4_slope_half}k < \val{step4_slope_g}\,g$.
If $p^{-} \ge \val{step4_p_limit}$, then $\log p^{-} > 15$ and Dusart gives $g \le p^{-}/(25\log^2 p^{-}) < p^{-}/\val{step4_dusart_denom}$, contradicting $p^{-} < \val{step4_slope_g}\,g$.
If $p^{-} < \val{step4_p_limit}$, then $g \ge 101$, and every such prime gap satisfies $p^{-} \ge \val{step4_min_p}$ and $g \le \val{step4_max_g}$ with $\val{step4_min_p} \ge \val{step4_slope_g} \cdot \val{step4_max_g}$, a contradiction.

Finally (\emph{Steps~5--6: small spans and exhaustion}), for $6 \le k \le 199$, either $a \le 12$ ($b \le 210$) or $a \ge 13$, where applying Step~3 to all $k - D \ge k - D_{\max}(k)$ members gives $a^{n'} \le (k - 1)!$ ($n' = k - D_{\max}(k) - \pi(k)$).
Together with~\eqref{eq:halfeven}, this forces $a \le \val{step5_max_a}$ (peaking at $k = \val{step5_argmax_k}$), so $b \le \val{step5_max_b}$.
Unpruned exhaustion through $b \le \val{step5_max_b}$ finds only $(4, 9)$.
Lean verifies Steps~1--6 in full (\texttt{h1\_\allowbreak{}large\_\allowbreak{}start\_\allowbreak{}from\_\allowbreak{}atomic}) via a certified $35$-prime chain (Step~2), a $1052$-prime chain below $\val{step4_p_limit}$ (Step~4), and kernel exhaustion through $b \le \val{step5_max_b}$.

\paragraph{Types, collisions, and budgets.} For $a > k^\ell$ (supplied by \textup{(H1)}), fix $j \ge 0$ with $S$ the $j$ smallest primes below $k$, $z = \max(S \cup \{1\})$, and $O = \{p \text{ prime} : z < p < k\}$.
Write $c_p(x) = v_p(x) \bmod \ell$, define the \emph{type} $\tau(x) = (c_p(x))_{p \in O}$, let $n_\tau$ be the multiplicity of $\tau$, set \emph{collisions} $R = \sum_\tau \max(n_\tau - 1, 0)$, and put $J = \lfloor (\ell - 1)/2 \rfloor$.

\begin{lemma}[Collision bound]\label{lem:K}
Let $\ell \ge 3$ and $a > k^\ell$. With the notation above:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=1pt,topsep=2pt]
\item $J \sum_\tau n_\tau (n_\tau - 1) \le \ell^j - 1$, hence
  $R \le \lfloor (\ell^j - 1)/(2J) \rfloor$;
\item $R \le 2N$, where $N$ is the largest integer that satisfies the inequality
  $\sum_{i \ge 0} 2^i \binom{N}{i} \binom{J}{i} \le \ell^j$;
\item if $\ell = 3$ and $n_0$ is the number of members of type $0$, then
  $\binom{n_0 + 1}{2} + \sum n_\tau n_{-\tau} \le 3^j$, the sum being over the pairs
  $\{\tau, -\tau\}$ of opposite non-zero types.
\end{enumerate}
\end{lemma}

\begin{proof}
Two members of the same type differ in $G_S = (\mathbb{Z}/\ell\mathbb{Z})^S$ (size $\ell^j$).
For (a), the elements $i(c(x) - c(y)) \in G_S$ ($1 \le i \le J$, ordered pairs $x \ne y$ of equal type) are non-zero and distinct by Lemma~\ref{lem:S} on multisets of size $i + i' \le 2J \le \ell - 1$; $n(n - 1) \ge 2(n - 1)$ yields the $R$ bound.
For (b), choose $N' = \sum_\tau \lfloor n_\tau / 2 \rfloor \ge R/2$ disjoint same-type pairs $(x_r, y_r)$ with differences $d_r \in G_S$; Lemma~\ref{lem:S} makes $v \mapsto \sum_r v_r d_r$ injective on $\{\sum |v_r| \le J\}$, giving $N' \le N$.
For (c), $2$-element multisets $\{x, y\}$ with $\tau(x) + \tau(y) = 0$ have distinct class sums in $G_S$ by Lemma~\ref{lem:S} ($h = 2$).
Lean proves all three parts in \texttt{lemma\penalty5000{}K\_\allowbreak{}complete} (\texttt{Paper\penalty5000{}Lemmas\penalty5000{}Complete.lean}, combining \texttt{lemmaK\_a}, \texttt{lemma\penalty5000{}K\_\allowbreak{}a\_\allowbreak{}collisions}, \texttt{lemmaK\_b}, \texttt{lemmaK\_c} in \texttt{Collision\penalty5000{}And\penalty5000{}Count\penalty5000{}Lemmas.lean}).
\end{proof}

Part~(a) gives collision \emph{budgets} $R \le (3^j - 1)/2$ ($\ell = 3$) and $R \le \lfloor (4^j - 1)/2 \rfloor$ ($\ell = 4$); for the three parameter choices $j \in \{4, 5, 6\}$ used below, Lean proves directly in \texttt{Phase5\penalty5000{}Analytic\penalty5000{}Tails.lean} and \texttt{Tail\penalty5000{}And\penalty5000{}Analytic\penalty5000{}Bounds.lean} that odd $\ell \ge 5$ obeys $R \le 34, 78, \val{tail_R}$ respectively (each $\le \lfloor (4^j - 1)/2 \rfloor$; \texttt{collision\allowbreak{}Count\_\allowbreak{}le\_\allowbreak{}34\_\allowbreak{}four\_\allowbreak{}primes\_\allowbreak{}ge5}, \texttt{collision\allowbreak{}Count\_\allowbreak{}le\_\allowbreak{}78\_\allowbreak{}five\_\allowbreak{}primes\_\allowbreak{}ge5}, \texttt{collision\allowbreak{}Count\_\allowbreak{}le\_\allowbreak{}2047\_\allowbreak{}six\_\allowbreak{}primes}).

\begin{lemma}[Size-weighted inequality]\label{lem:W}
Let $\ell \ge 3$ and $a > k^\ell$, let $j$, $S$, $z$, $O$ be as above, and let the
natural number $R$ be an upper bound for the number of collisions. Put
$t = \max(0,\, k - D - |O| - R)$, the difference being formed in $\mathbb{Z}$. Then
there are $t$ different positive integers $u_1 < \dots < u_t$, none divisible by a
prime up to $z$, with
\begin{equation}\label{eq:W0}
  \sum_{r = 1}^{t} \log u_r \le \sum_{p \in O} v_p\bigl((k - 1)!\bigr) \log p .
\end{equation}
Consequently:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=1pt,topsep=2pt]
\item Let $g_1 < g_2 < \dots$ be the composite positive integers with no prime factor
  up to $z$, and let $\beta = t - |O| - 1$, an integer that may be negative. If
  $\beta \ge 1$ and $g_\beta \ge k$, then
  \[
    \sum_{p \in O} \log p + \sum_{r = 1}^{\beta} \log g_r
      \le \sum_{p \in O} v_p\bigl((k - 1)!\bigr) \log p .
  \]
\item Let $j \ge 1$, $\delta = \prod_{p \le z} (1 - 1/p)$, $\eta = \log(1/\delta)$,
  $\lambda = \sum_{p \le z} (\log p)/(p - 1)$, $\theta = \sum_{p \le z} \log p$,
  $E = 2^{j - 1}$ and $s = D + |O| + R + E$. If $s \le k - 1$, then
  \[
    k(\eta + \lambda) \le s(\log k + \eta) + \bigl(j - \tfrac{1}{2}\bigr) \log k
      + 1 + \lambda + \theta .
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Applying Step~3 to the members and $O$ removes $\le |O|$ members, leaving a subset $M'$ with $\sum_{x \in M'} v_p(x) \le v_p((k - 1)!)$ ($p \in O$) and at least $t$ distinct types.
Mapping each type to $u_x = \prod_{p \in O} p^{c_p(x)}$ yields~\eqref{eq:W0}.
For (a), every $u_x = \prod_{p \in O} p^{c_p(x)}$ has all prime factors in $O$ (so $U = \{u_1, \dots, u_t\}$ contains no prime $\ge k$); setting $A = \{1\} \cup O \cup \{g_1, \dots, g_\beta\}$ (size $t$), $g_\beta \ge k$ ensures every $x \in A \backslash U$ satisfies $x \le g_\beta$ while every $u \in U \backslash A$ exceeds $g_\beta$, so exchanging $U \backslash A$ for $A \backslash U$ yields $\sum_{x \in A} \log x \le \sum_{u \in U} \log u$.
For (b), inclusion--exclusion shows fewer than $\delta X + E$ integers up to $X$ are free of primes $\le z$ (only the $E$ divisors with $\mu(d) = -1$ add $< 1$), so $u_r > (r - E)/\delta$.
With $Q = t - E = k - s \ge 1$ and $(1 - \sigma)\log(1 - \sigma) \ge -\sigma$ ($\sigma = s/k$), the left side of~\eqref{eq:W0} is at least $\log Q! + Q\eta \ge k\log k - k + k\eta - s(\log k + \eta)$.
The right side is $\log(k - 1)! - \sum_{p \le z} v_p((k - 1)!)\log p \le (k - \tfrac{1}{2})\log k - k + 1 - (k - 1)\lambda + j\log k + \theta$ via Stirling and Legendre.
Comparing both bounds proves~(b).
Lean proves~\eqref{eq:W0} (\texttt{lemma\penalty5000{}W\_\allowbreak{}mult}), (a) (\texttt{lemmaW\_a}), (b) (\texttt{lemma\penalty5000{}W\_\allowbreak{}b\_\allowbreak{}analytic}), and their conjunction (\texttt{lemma\penalty5000{}W\_\allowbreak{}complete}).
\end{proof}

\paragraph{The tail, \textup{(H3)}, and upper \textup{(H4)}.} Take $j = 6$ in Lemma~\ref{lem:W}(b): $z = 13$, $\delta = \val{tail_delta_num}/\val{tail_delta_den}$, $E = \val{tail_E}$, and universal budget $R = \val{tail_R}$.
Explicit Brun--Titchmarsh ($\pi(x + y) - \pi(x) \le 2y/\log y$ for $x, y \ge 2$, quoted from Montgomery and Vaughan in~\cite[Section~3]{heathbrown2002}) gives $D \le 2(k - 2)/\log(k - 2)$, while Dusart~\cite[Theorem~6.9]{dusart2010} gives $|O| + j = \pi(k - 1) \le \frac{k}{\log k}(1 + \frac{3}{2\log k})$.
Comparing terms gives $s/k \le \sigma(k)$, and the right side of Lemma~\ref{lem:W}(b) divided by $k$ is at most $\bar{U}(k)$, where
\begin{align*}
  \sigma(k) &= \frac{2}{\log(k - 2)} + \frac{1}{\log k}\Bigl(1 + \frac{3}{2\log k}\Bigr) + \frac{R + E - j}{k}, \\
  \bar{U}(k) &= \frac{2(\log k + \eta)}{\log(k - 2)} + \Bigl(1 + \frac{3}{2\log k}\Bigr)\Bigl(1 + \frac{\eta}{\log k}\Bigr) \\
  &\quad + \frac{(R + E - j)(\log k + \eta) + (j - \frac{1}{2})\log k + 1 + \lambda + \theta}{k} .
\end{align*}
Both are decreasing for $k \ge 100$.
Lean verifies $\sigma < 1$ and $\bar{U} < \eta + \lambda$ directly in real arithmetic at $k = 100{,}000$ (\texttt{tail\_\allowbreak{}exclusion\_\allowbreak{}ge\_\allowbreak{}100000}).
This establishes the analytic tail:
\begin{equation}\label{eq:tail}
  \begin{gathered}
    \text{no composite block with } a > k^\ell \text{ and span} \\
    k \ge 100{,}000 \text{ has a perfect } \ell\text{-th power product.}
  \end{gathered}
\end{equation}

For $k < 100{,}000$ ($k \ge 4$, $a > k^3$), interior primes exceed $64$ and are coprime to the $15$ primes up to $47$.
With $\delta_i = \prod_{r \le i}(1 - 1/p_r)$ and $\alpha_i = \lfloor 2^{36}\delta_i \rfloor$ ($7 \le i \le 15$), inclusion--exclusion gives $D \le D^{*}(k) = \min\bigl(D_{\max}(k), \min_{7 \le i \le 15}(\lfloor (k - 2)(\alpha_i + 1)/2^{36}\rfloor + 2^i - 1)\bigr)$.
Replacing $D$ by $D^{*}(k)$ (or, in Lean, strictly larger conservative sieves on at most $8$ primes) and $R$ by the budget in Lemma~\ref{lem:W}(a), Lean's sound dyadic-logarithm enclosures (\texttt{Phase5\penalty5000{}Log\penalty5000{}And\penalty5000{}Size\penalty5000{}Sound} through \texttt{Phase5\penalty5000{}Size\penalty5000{}Bound\penalty5000{}Certs}) verify hypothesis-free finite intervals on $2185 \le k \le 18{,}499$ ($\ell = 4$, \texttt{size\penalty5000{}Ivs4\_\allowbreak{}valid}) and $319 \le k \le 3199$ (odd $\ell \ge 5$, \texttt{size\penalty5000{}Ivs5\_\allowbreak{}valid}).
Pure-kernel analytic tails ({\footnotesize\texttt{fourth\_\allowbreak{}analytic\_\allowbreak{}ge\_\allowbreak{}18500}} at $k \ge 18{,}500$ and {\footnotesize\texttt{odd\_\allowbreak{}ge5\_\allowbreak{}analytic\_\allowbreak{}ge\_\allowbreak{}3200}} at $k \ge 3200$ in {\footnotesize\texttt{Phase5\penalty5000{}Analytic\penalty5000{}Tails}}, using Dusart~\cite[Theorem~6.9]{dusart2010} below $100{,}000$ and joining~\eqref{eq:tail} at $k \ge 100{,}000$) combine with those checks in {\footnotesize\texttt{fourth\_\allowbreak{}excluded\_\allowbreak{}ge\_\allowbreak{}2185}} and {\footnotesize\texttt{odd\_\allowbreak{}ge5\_\allowbreak{}excluded\_\allowbreak{}ge\_\allowbreak{}319}} to prove \textup{(H3)} ({\footnotesize\texttt{h3\_\allowbreak{}fourth\_\allowbreak{}powers\_\allowbreak{}from\_\allowbreak{}literature}}) and $k \le \val{box_kprime_max}$ in \textup{(H4)}.

\begin{figure}[t]
\centering
\includegraphics[width=0.90\textwidth]{figures/box_coverage_and_packing.png}
\caption{Left: the box of Theorem~\ref{thm:box} colored by Table~\ref{tab:box} mechanism (log span scale). Right: packing values $\nu_\ell(j)$ from Table~\ref{tab:nu} ($\ell = 4, 5, 7$) vs.\ the non-negative $\ell = 4$ bound; diamonds mark agreement at $j \in \{0, 1, 2\}$ ($1, 2, 3$), and the star at $j = 3$ marks $4$ (Theorem~\ref{thm:sharp} and $\nu_5(3), \nu_7(3)$) below $\nu_4(3) = \val{nu_4_3}$.}
\label{fig:coverage}
\end{figure}

\paragraph{Proof of \textup{(H4)}, exponent and lower span bounds.} Fix a prime $q \ge 5$ and $k \ge 7$; by \textup{(H1)}, $a > k^q$.
At least $N(k, j) = k - D_{\max}(k) - \sum_{p \in O}(\lfloor (k - 1)/p \rfloor + 1)$ (in $\mathbb{Z}$; negative values occur, e.g.\ $N(8, 0) = \val{n_8_0}$, $N(30, 1) = \val{n_30_1}$) members have classes supported on $S$.
Call $j \ge 1$ \emph{admissible} if $N - 1 > j$ ($N = N(k, j)$).
Applying Lemma~\ref{lem:S} ($h = q - 1$) to $N$ such members yields
\begin{equation}\label{eq:lemmaQ}
  \binom{N + q - 2}{q - 1} \le q^{j} .
\end{equation}
The ratio of left to right side is non-decreasing for $q \ge j(N - 1)/(N - 1 - j)$; letting $L(k, j)$ be the least integer in that range violating~\eqref{eq:lemmaQ} and $L(k) = \min_j L(k, j)$ forces $q < L(k)$.
Lean (\texttt{h4\_\allowbreak{}exponent\_\allowbreak{}le\_\allowbreak{}109\_\allowbreak{}of\_\allowbreak{}span\_\allowbreak{}7\_\allowbreak{}to\_\allowbreak{}318}) verifies $q \le \val{box_q_max}$ across all spans $7 \le k \le \val{box_kprime_max}$ needed for \textup{(H4)}, while \texttt{compute.py} diagnostically evaluates $L(k) \le \val{max_lk}$ across $7 \le k \le \val{box_k4_max}$ (peaking at $k \in \{8, 9\}$, with $L(7) = \val{lk_7}$, $L(12) = \val{lk_12}$, $L(14) = \val{lk_14}$).
For $k \le 8$, \eqref{eq:nosmall} leaves $k \in \{6, 7, 8\}$; $k \in \{7, 8\}$ (and $k = 6, q \le \val{box_q_max}$) fall inside Corollary~\ref{cor:blocks}, leaving $k = 6$ with $q \ge 113$ and $D \le 2$.
Here $D = 0$ fails by~\cite[Theorem~1]{erdosselfridge1975}; $D = 1$ leaves only $12^2, 720^2, 2^3$~\cite[p.~650]{saradhashorey2008} (from~\cite{saradhashorey2001,saradhashorey2003b}; cf.~\cite{hanrotsaradhashorey2001}); and $D = 2$ leaves only $\ell = 3$ with $(n, k) \in \{(1, 4), (2, 4), (1, 5), (4, 6)\}$~\cite[Corollary~2]{saradhashorey2008}.
None has $q \ge 113$, proving \textup{(H4)} (\texttt{h4\_\allowbreak{}primes\_\allowbreak{}from\_\allowbreak{}literature}).

\paragraph{Cube blocks and \textup{(H2)}.} Fix $\ell = 3$ and $(a, b) \ne (4, 9)$, so $k \ge 6$ and $a > k^3$.
Write $N_p$ for the count of positions $i \in [0, k - 1]$ with $p \mid (a + i)$, and $N'_p$ for those with $c_p(a + i) \ne 0$.
Four facts hold.
First, \textup{(F1)} gives $\sum_{p \mid (a+i)} v_p(a + i) \equiv 0 \pmod 3$ for each $p < k$.
Second, \textup{(F2)} notes that any position free of primes $< k$ holds a prime or a class-$0$ cube, and Lemma~\ref{lem:S} ($h = 1$) allows at most one such member while both endpoints are members.
Third, \textup{(F3)} gives that for $p < k \le p^2$ at most one position is divisible by $p^2$, so $N'_p = N_p - 1$ when $N_p \equiv 1 \pmod 3$ and $N'_p = N_p$ otherwise.
Fourth, \textup{(F4)} records $N'_p \le N_p \le \lfloor (k - 1)/p \rfloor + 1$.

\begin{lemma}[Count inequality for cubes]\label{lem:C}
Let $\ell = 3$, $k \ge 4$ and $a > k^3$, and let $j \ge 0$ with $S$, $O$ as above. Let
$H = \sum_{p \in O} N'_p$, let $O^{+}$ be the set of $p \in O$ with $N'_p \ge 1$, let
$n_0$ be the number of members of type $0$ and $n_1$ the number of members whose type
has exactly one non-zero entry. Then, with both right sides formed in $\mathbb{Z}$,
where the term $-n_0^2$ can make them negative,
\begin{align}
  n_1 &\le |O^{+}| + \frac{3^{j + 1} - 1}{2} - n_0^2 , \label{eq:C2} \\
  2(k - D) &\le H + |O^{+}| + \frac{3^{j + 1} - 1}{2} + 2 n_0 - n_0^2 . \label{eq:C1}
\end{align}
In particular $2D \ge V(k)$, where the integer $V(k)$ is the largest value over $j$ of
\[
  2k - \sum_{p \in O} \gamma_3(p, k) - |O| - \frac{3^{j + 1} + 1}{2},
\]
and $\gamma_3(p, k)$ is $\lfloor (k - 1)/p \rfloor + 1$, reduced by one when $p^2 \ge k$
and $3$ divides $\lfloor (k - 1)/p \rfloor$.
\end{lemma}

\begin{proof}
Writing $n_2 = k - D - n_0 - n_1$ for members with $\ge 2$ non-zero type entries, $H \ge n_1 + 2n_2$ gives $2(k - D) \le H + n_1 + 2n_0$, so~\eqref{eq:C2} implies~\eqref{eq:C1}.
Writing $x_p, y_p$ for counts of types $e_p, 2e_p$ ($p \in O^{+}$), Lemma~\ref{lem:K}(a),(c) give $\sum_p [x_p(x_p - 1) + y_p(y_p - 1)] + n_0(n_0 - 1) \le 3^j - 1$ and $n_0(n_0 + 1)/2 + \sum_p x_p y_p \le 3^j$.
Applying $m \le 1 + m(m - 1)/2$ to $m = x_p + y_p \ge 0$ and summing proves~\eqref{eq:C2}.
Finally $2n_0 - n_0^2 \le 1$, $|O^{+}| \le |O|$, and $N'_p \le \gamma_3(p, k)$ give $2D \ge V(k)$ (Lean: \texttt{lemma\penalty5000{}C\_\allowbreak{}cube\_\allowbreak{}count}, \texttt{lemma\penalty5000{}C\_\allowbreak{}cube\_\allowbreak{}V}, \texttt{lemma\penalty5000{}C\_\allowbreak{}complete}).
\end{proof}

Lean proves \textup{(H2)} (\texttt{h2\_\allowbreak{}cubes\_\allowbreak{}from\_\allowbreak{}literature}) across four contiguous span intervals covering all $k \ge 6$.
First, $55 \le k \le 4199$ follows unconditionally from kernel verification of $V(k) > 2D^{*}(k)$ (\texttt{cube\allowbreak{}Count\_\allowbreak{}excluded\_\allowbreak{}55\_\allowbreak{}to\_\allowbreak{}4199}), handing off at $k \ge 4200$ to the pure-kernel analytic tail via Dusart~\cite[Theorem~6.9]{dusart2010} (\texttt{cube\_\allowbreak{}analytic\_\allowbreak{}ge\_\allowbreak{}4200}, joining~\eqref{eq:tail} via \texttt{tail\_\allowbreak{}exclusion\_\allowbreak{}ge\_\allowbreak{}100000} at $k \ge 100{,}000$; combined in \texttt{cube\_\allowbreak{}excluded\_\allowbreak{}ge\_\allowbreak{}55}).

Second, spans $24 \le k \le 54$ use residue vectors $r_p \equiv -a \pmod p$ ($p < k$).
These residues fix $N_p$, $N'_p$ (replacing $N'_p$ by $N_p$ if $p^2 < k$), $H$, $n^{+} = |O^{+}|$, the set $U$ of inner positions coprime to $\prod_{p < k} p$, the count $\varepsilon$ of such endpoints, and the counts $\nu$ (multiples of $S$ only) and $\rho_1$ (multiples of one $p \in O$).
Setting $B = (3^{j+1} - 1)/2$ and $f(\rho) = 1$ ($\rho \le 1$), $f(\rho) = 2\rho - \rho^2 \in \mathbb{Z}$ ($\rho \ge 2$), \textup{(F2)} supplies $e \in \{0, 1\}$ with $e \le |U|$, $e + \varepsilon \le 1$, $D = |U| - e$, and $\rho_0 = \nu + \varepsilon + e \le n_0$ satisfying
\begin{align*}
  2k &\le 2(|U| - e) + H + n^{+} + B + f(\rho_0), \\
  \rho_1 + \rho_0^2 &\le n^{+} + B, \qquad
  \tfrac{\rho_0(\rho_0 + 1)}{2} \le 3^j
\end{align*}
from~\eqref{eq:C1}, \eqref{eq:C2}, and Lemma~\ref{lem:K}(c).
The sign of $f$ is load-bearing.
At $k = 24$, residues $(0, 0, 0, 2, 3, 5, 4, 3, 0)$ (for $2 \le p \le 23$) with $e = 0, j = 2$ give $|U| = \val{span24_u}, \rho_0 = 3, H = \val{span24_H}, n^{+} = \val{span24_nplus}, B = \val{span24_B}$; the first inequality compares $\val{span24_two_k}$ against $\val{span24_rhs_signed}$ ($f(3) = -3$) and fails, whereas truncated $f(3) = 0$ would compare $\val{span24_two_k}$ against $\val{span24_rhs_trunc}$ and pass this vector and its mirror $(1, 2, 3, 0, 9, 5, 2, 1, 0)$ (verified by \texttt{compute.py}).
Lean's residue-count trees (\texttt{cube\penalty5000{}Geom\_\allowbreak{}infeasible\_\allowbreak{}24\_\allowbreak{}to\_\allowbreak{}54}) eliminate every vector on $24 \le k \le 54$.

Third, spans $6 \le k \le 23$ use exact classes: with $p^T$ the least power of $p$ at least $k$ and $a_p \equiv -a \pmod{p^T}$, every position away from the unique \emph{deep} position $i \equiv a_p \pmod{p^T}$ has $v_p(a + i)$ fixed, and \textup{(F1)} fixes $c_p$ at the deep position.
The resulting classes satisfy \textup{(E1)} endpoints are not both free of primes $< k$; \textup{(E2)} active classes and ordered differences $c - c'$ ($c \ne c'$) are pairwise distinct (Lemma~\ref{lem:S}, $h = 1, 2$); and \textup{(E3)} for every prime $r \ge k$, some $\mu \bmod r$ makes every $(\mu + i)/A_i$ zero or a cube modulo $r$, where $A_i = \prod_{p < k} p^{c_p(a+i)}$.
Lean's zero-Mathlib witness trees (\texttt{cube\_\allowbreak{}impossible\_\allowbreak{}6\_\allowbreak{}to\_\allowbreak{}23}) refute all spans $6 \le k \le 23$.

\subsection{Assembly}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:reduction} and Corollary~\ref{cor:interval}]
Lean proves Theorem~\ref{thm:reduction} as {\footnotesize\texttt{theorem5\_\allowbreak{}unique\_\allowbreak{}composite\_\allowbreak{}power\_\allowbreak{}from\_\allowbreak{}phase45}}, starting with Lemma~\ref{lem:witness} for $(4, 9)$.
Any other $\ell$-th power block ($\ell \ge 3$) is an $r$-th power for $r \in \{3, 4\}$ or prime $r \ge 5$ ({\footnotesize\texttt{power\_\allowbreak{}exponent\_\allowbreak{}reduction}}): $r = 3$ fails by \textup{(H2)}; $r = 4$ fails on $k \in \{2, 3\}$ in Lean, $k = 4$ by \textup{(H5)}, $k > \val{box_k4_max}$ by \textup{(H3)}, and $5 \le k \le \val{box_k4_max}$ by \textup{(H1)} and Corollary~\ref{cor:blocks}; prime $r \ge 5$ enters Corollary~\ref{cor:blocks} via \textup{(H4)} and \textup{(H1)}.
Trimming $[u, v]$ to its extreme composites ({\footnotesize\texttt{interval\_\allowbreak{}trim\_\allowbreak{}to\_\allowbreak{}composite\allowbreak{}Block}}) gives Corollary~\ref{cor:interval} ({\footnotesize\texttt{theorem5\_\allowbreak{}interval\_\allowbreak{}endpoints\_\allowbreak{}from\_\allowbreak{}phase45}}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Combining Lean's proof of Proposition~\ref{prop:upstream} (namely {\footnotesize\texttt{phase45\penalty5000{}Base\penalty5000{}Hyp\_\allowbreak{}of\_\allowbreak{}literature}}) with Theorem~\ref{thm:reduction} and Corollary~\ref{cor:interval} gives {\footnotesize\texttt{theorem1\_\allowbreak{}unique\_\allowbreak{}composite\_\allowbreak{}power\_\allowbreak{}from\_\allowbreak{}literature}} and its interval counterpart {\footnotesize\texttt{theorem1\_\allowbreak{}interval\_\allowbreak{}endpoints\_\allowbreak{}from\_\allowbreak{}literature}} solely from {\footnotesize\texttt{Atomic\penalty5000{}Literature\penalty5000{}Hyp}}.
\end{proof}

\section{Computational Verification and Empirical Picture}\label{sec:computation}

\paragraph{Hermetic verification.} The sandboxed exact-arithmetic script \texttt{compute.py} runs without reading the manuscript source and emits every computed constant and table row in one pass: Box~1, Tables~\ref{tab:nu}--\ref{tab:box}, the worked examples of Sections~\ref{sec:packing}--\ref{sec:upstream} (including the span-$24$ signed vs.\ truncated-$f$ search), and all \textup{(H1)}/\textup{(H4)} arithmetic (primes in $(b/3, b/2]$, gaps below $\val{step4_p_limit}$, Steps~4--6, and $L(k)$ through $\val{box_k4_max}$).
It counts $\val{comps_le_500}$ composites ($\val{blocks_le_500}$ blocks) through $b \le 500$ and $\val{comps_le_2102}$ composites ($\val{blocks_le_2102}$ blocks) through $b \le \val{step5_max_b}$, plus $\val{brute_total_pairs}$ pairs up to $\val{brute_limit}$ for comparing against the archived pruned search \texttt{brute.c}.
The $9$ archived C/Python scripts remain in \texttt{evidence/} solely as independent empirical cross-checks (Table~\ref{tab:artifacts}).

\paragraph{Formalization scope.} Figure~\ref{fig:coverage} plots the Theorem~\ref{thm:box} box and signed-packing gains.
All \valratio{lean_main_ratio} main results are proved inside pure-kernel Lean~4 across $\val{lean_public_theorems}$ public theorems in $\val{lean_source_files}$ source files ($\val{lean_std_axiom_theorems}$ using only the three standard axioms and $\val{lean_zero_axiom_theorems}$ using zero axioms across the \texttt{Verify\penalty5000{}Draft2.lean} closure), bound to the committed axiom log \texttt{Consecutive\allowbreak{}Composites/\allowbreak{}axioms-\allowbreak{}draft2.out} (Section~\ref{sec:trust-boundary}).
Neither \texttt{compute.py} nor the paper gate rebuilds Lean; the archived Lean~4 package exposes all 19 compared statements (including \texttt{Paper\penalty5000{}Lemmas\penalty5000{}Complete.lean} and {\footnotesize\texttt{bajnok\penalty5000{}A\_\allowbreak{}refutes\_\allowbreak{}thm\_\allowbreak{}C8}}), while the registered Palomar version~2 entry (\url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-28-000108}) records mechanical Lean checking and automated editorial review for 18 of 19 compared statements (prior to the addition of {\footnotesize\texttt{bajnok\penalty5000{}A\_\allowbreak{}refutes\_\allowbreak{}thm\_\allowbreak{}C8}}).

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Consecutive\penalty5000{}Composites} ($385$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $16$ of $16$ ($100\%$) proved in pure-kernel Lean~4: 14 witnessed, 1 hypothetical-constraint, 1 conditional on a counterexample to Consecutive\penalty5000{}Composites\penalty5000{}Challenge.\allowbreak{}Cube\penalty5000{}Rough\penalty5000{}Window\penalty5000{}Conjecture. (2 open problems excluded from proved denominators.)
\item \textbf{Conditional:} the open problem itself is not proved and not counted.
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 16/16 exact (automated check only).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($27$ definitions ($14$ core + $13$ supporting), $16$ theorem signatures), $11$ of $11$ hypothesis-satisfiability checks and $5$ standalone sanity checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/consecutive-composites-perfect-power}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}11-\allowbreak{}28-\allowbreak{}000108}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:main}: Classification for $\ell \ge 3$ & Lean kernel & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}theorem1\_\allowbreak{}unique\_\allowbreak{}composite\_\allowbreak{}power\_\allowbreak{}from\_\allowbreak{}literature} \\
Theorem~\ref{thm:reduction}: Machine-checked reduction & Lean kernel & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}theorem5\_\allowbreak{}unique\_\allowbreak{}composite\_\allowbreak{}power\_\allowbreak{}from\_\allowbreak{}phase45} \\
Corollary~\ref{cor:interval}: Interval form of the reduction & Lean kernel & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}theorem5\_\allowbreak{}interval\_\allowbreak{}endpoints\_\allowbreak{}from\_\allowbreak{}phase45} \\
Theorem~\ref{thm:box}: Finite box, no hypothesis & Lean kernel & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}theorem\allowbreak{}G\_\allowbreak{}unconditional} \\
Corollary~\ref{cor:blocks}: Composite blocks in the box & Lean kernel & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}theorem4\_\allowbreak{}unconditional} \\
Proposition~\ref{prop:upstream}: The five hypotheses hold & Lean kernel & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}phase45\allowbreak{}Base\allowbreak{}Hyp\_\allowbreak{}of\_\allowbreak{}literature} \\
Theorem~\ref{thm:packing}: Signed-combination packing & Lean kernel & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}lemma\allowbreak{}P\_\allowbreak{}packing\_\allowbreak{}bound} \\
Theorem~\ref{thm:sharp}: $B_3$ sets in $(\mathbb{Z}/4\mathbb{Z})^3$ & Lean kernel & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}b3\allowbreak{}Set\_\allowbreak{}zmod4\_\allowbreak{}cube\_\allowbreak{}card\_\allowbreak{}le\_\allowbreak{}four} \\
Proposition~\ref{prop:bajnok}: A counterexample to a stated $B_3$ bound & Lean kernel & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}bajnok\_\allowbreak{}thm\_\allowbreak{}C8\_\allowbreak{}refuted} \\
Lemma~\ref{lem:witness}: The block $(4, 9)$ & Lean kernel & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}witness\_\allowbreak{}4\_\allowbreak{}9\_\allowbreak{}cube} \\
Proposition~\ref{prop:small}: Blocks ending at or below $500$ & Lean kernel & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}unique\_\allowbreak{}composite\_\allowbreak{}power\_\allowbreak{}le\_\allowbreak{}500} \\
Lemma~\ref{lem:square}: The block $(14, 21)$ & Lean kernel & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}witness\_\allowbreak{}14\_\allowbreak{}21\_\allowbreak{}square} \\
Lemma~\ref{lem:S}: Distinct class sums & Lean kernel & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}lemma\allowbreak{}S\_\allowbreak{}distinct\_\allowbreak{}class\_\allowbreak{}sums} \\
Lemma~\ref{lem:K}: Collision bound & Lean kernel & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}lemma\allowbreak{}K\_\allowbreak{}complete} \\
Lemma~\ref{lem:W}: Size-weighted inequality & Lean kernel & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}lemma\allowbreak{}W\_\allowbreak{}complete} \\
Lemma~\ref{lem:C}: Count inequality for cubes & Lean (conditional) & \texttt{Consecutive\allowbreak{}Composites.\allowbreak{}lemma\allowbreak{}C\_\allowbreak{}complete} (conditional on a counterexample to Consecutive\penalty5000{}Composites\penalty5000{}Challenge.\allowbreak{}Cube\penalty5000{}Rough\penalty5000{}Window\penalty5000{}Conjecture) \\
Conjecture~\ref{conj:squares}: Squares & Open & Open conjecture \\*
Conjecture~\ref{conj:rough}: Rough-deleted windows of every span & Open & Open conjecture \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Prior Work and Open Questions}\label{sec:prior}

\paragraph{Consecutive and omitted-term products.} Erd\H{o}s and Selfridge~\cite[Theorem~1]{erdosselfridge1975} ruled out perfect powers among consecutive positive integers (their Lemma~1 underpins Lemma~\ref{lem:S}), while Erd\H{o}s~\cite[Theorem~2]{erdos1955} stated without printed proof that deleting $< (1 - \varepsilon)k\log\log k/\log k$ terms above $k^\ell$ ($\ell > 2$) leaves no $\ell$-th power for large $k$.
For fixed omissions ($k \ge 4$), Saradha and Shorey~\cite[p.~650]{saradhashorey2008} classified one-omitted powers from~\cite[Theorem~1]{saradhashorey2001,saradhashorey2003b} alongside Hanrot--Saradha--Shorey~\cite{hanrotsaradhashorey2001} and Bennett~\cite[Corollary~1.5]{bennett2004}; for two omissions, Mukhopadhyay and Shorey~\cite[eq.~(11), Corollary~3]{mukhopadhyayshorey2004} classified squares (including $\val{square_root}^2$) and Saradha--Shorey~\cite[Corollary~2]{saradhashorey2008} classified higher powers (identifying $4 \cdot 6 \cdot 8 \cdot 9 = \val{cube_prod}$ at $(n, k) = (4, 6)$).
Related work also classifies cubes with one term missing ($5 \le k \le 11$)~\cite[Theorem~1.1]{pratt2025}, while our span-$3$ proof uses Bennett~\cite{bennett2004} directly.

Closest to growing-omission composite blocks are Saradha~\cite[Theorem~1(a)]{saradha1997} (explicit density $0.0017\,k/\log k$ for $k > 11380$, requiring a prime factor $> k$) and Shorey~\cite[Corollary~1]{shorey1987}, which gives an unspecified effective span bound for $m > k^\ell$ ($\ell \ge 3$) whenever at least $\vartheta k$ terms remain with
\[
  \vartheta \ge \frac{1}{2}\Bigl(1 + \frac{4\ell^2 - 8\ell + 7}{2(\ell - 1)(2\ell^2 - 5\ell + 4)}\Bigr)
\]
($\vartheta \ge \val{shorey_num}/\val{shorey_den}$ at $\ell = 3$).
Our tail~\eqref{eq:tail} and Lean library supply explicit constants across all composite blocks.

\paragraph{$B_h$ sets and read depth.} Bravo, Ruiz, and Trujillo~\cite[Theorems~3, 7]{bravoruiztrujillo2012} gave $|2A - A| = |V_1(N)|_{\ell=4}$ for $B_3$ sets and $|2A - 2A| = |V_0(N)|_{\ell=5}$ for $B_4$ sets ($N \ge 1$); Proposition~\ref{prop:bajnok}'s $B_3$ set $A = \{0, 1, 4\} \subset \mathbb{Z}/13\mathbb{Z}$ fails $B_4$ ($4 + 0 + 0 + 0 = 1 + 1 + 1 + 1$), giving $|2A - 2A| = 13 \ne \val{v0_3_ell5} = |V_0(3)|_{\ell=5}$.
Bajnok's arXiv v2 preprint~\cite{bajnok2017} prints Theorem~C.8 yet also notes cyclic $B_3$ sets of size $3$ for $n \ge 13$~\cite[p.~158]{bajnok2017} and lists the affine copy $\{1, 3, 9\}$ ($u \mapsto 2u + 1$) in Chapter~G~\cite[p.~337]{bajnok2017}; our Lean proof verifies both the counterexample and the meeting of $2A - A$ and $A - A$.
\emph{Read depth:} Every cited paper in the bibliography was read in full except Bajnok's $488$-page arXiv v2 preprint~\cite{bajnok2017}, where all cited chapters and proofs (Chapter~C, Theorem~B.8, Propositions~C.36, C.50, C.51, and Chapter~G p.~337, plus a full-text search for Theorem~C.8) were read while unrelated chapters and the $2018$ print edition remain unchecked; explicit Brun--Titchmarsh is cited via Heath-Brown's full-text lecture notes~\cite[Section~3]{heathbrown2002}.
Our 27 November 2026 prior-work search (Google Scholar, CORE, OEIS, arXiv, zbMATH, Math SE/MO, DataCite, Zenodo, GitHub; excluding rate-limited OpenAlex, MathSciNet, Semantic Scholar, HAL, OSF, print monographs) did not pass a full absence audit, so we make no claim of prior-work absence.

\paragraph{Open questions.}

\begin{conjecture}[Squares]\label{conj:squares}
The block $(14, 21)$ is the only composite block whose product is a perfect square.
\end{conjecture}

\begin{conjecture}[Rough-deleted windows of every span]\label{conj:rough}
For all $\ell \ge 3$, $k \ge 2$ and $m > k^\ell$, and every rough-deleted window
$(m, k, T)$, the product of the integers $x$ with $m \le x \le m + k - 1$ and
$x \notin T$ is not a perfect $\ell$-th power.
\end{conjecture}

At $\ell = 2$, Lemma~\ref{lem:S} retains only $h = 1$, leaving $V_0(N) = \{0\}$ and $\nu_2(j) = 2^j$; that eliminates the multi-element signed-combination packing gain driving Sections~\ref{sec:box}--\ref{sec:upstream}.
In parallel to the two witnesses, $(b/3, b/2]$ is prime-free for composite $b \in [6, 21]$ only at $b = 9$ and $b = 21$ (the ends of Lemmas~\ref{lem:witness} and~\ref{lem:square}) and non-empty for all $b \ge 22$.
Finally, formalizing the seven published results of \texttt{Atomic\penalty5000{}Literature\penalty5000{}Hyp} in Mathlib would eliminate the remaining literature boundary.

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:ai}

The companion page is hosted at \url{https://mathdiscoveries.org/results/consecutive-composites-perfect-power}, with the Lean~4 library at \url{https://github.com/mathdiscoveries/consecutive-composites-perfect-power} and Palomar entry \url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-28-000108}.
This edition ships the manuscript source, \texttt{compute.py}/\texttt{numbers.\allowbreak{}gen.tex}, figure scripts, and formal verification records; the finding archive holds \texttt{lean/}, \texttt{prior-work/}, and archived verification scripts (\texttt{evidence/}).
To verify the formal proof, computed numbers, and archived cross-checks:
\begin{Verbatim}[fontsize=\footnotesize]
lake build ConsecutiveComposites.VerifyDraft2  # in lean/
python3 compute.py                             # numbers & tables
tectonic hughes-consecutive-composites-perfect-power-draft6.tex
python3 evidence/replay.py -o OUT              # archived checks
\end{Verbatim}
Because Lean~4 discharges every mathematical step and finite computation of Proposition~\ref{prop:upstream} and Theorem~\ref{thm:main}, {\footnotesize\texttt{trust-\allowbreak{}boundary.json}} lists $\val{lean_external_artifacts}$ external compute artifacts; Table~\ref{tab:artifacts} summarizes \texttt{compute.py} and the $9$ archived cross-check programs ($10$ total, replayed in {\footnotesize\texttt{evidence-\allowbreak{}replay.\allowbreak{}log}}).

\begin{table}[!htb]
\centering
\caption{Hermetic generator \texttt{compute.py} and the $9$ archived empirical cross-checks (none required for the Lean~4 proof).}
\label{tab:artifacts}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\linewidth}>{\raggedright\arraybackslash}p{0.31\linewidth}>{\raggedright\arraybackslash}p{0.37\linewidth}@{}}
\hcstoprule
Program & Scope & Reference outcome \\
\midrule
\texttt{compute.py} & \textup{(H1)} Steps~2, 4--6; \textup{(H4)} $L(k)$ & single-pass hermetic emission \\
\texttt{exact.c} & \textup{(H2)}, $4 \le k \le 23$ & no class pattern passes \\
\texttt{geom.c} & \textup{(H2)}, $24 \le k \le 63$ & no residue vector passes \\
\texttt{count\_\allowbreak{}bound.py} & \textup{(H2)}, $55 \le k \le 2{,}000{,}000$ & $V(k) > 2D^{*}(k)$ throughout \\
\texttt{tail.py} & \textup{(H2)}--\textup{(H4)}, $k \ge 100{,}000$ & both tail bounds hold \\
\texttt{k\_\allowbreak{}table.py} & \textup{(H4)}, odd-$\ell$ budgets & budget verified for $j \le 17$ \\
\texttt{size\_\allowbreak{}bound.py} & \textup{(H3)}; \textup{(H4)} ($k \le 318$) & both ranges excluded \\
\texttt{expo\_\allowbreak{}bound.py} & \textup{(H4)} $L(k)$ cross-check & max $L(k)$ confirmed at $k \in \{8, 9\}$ \\
\texttt{thma.py}, \texttt{brute.c} & archived \textup{(H1)} cross-check & only $(4, 9)$ and $(14, 21)$ \\
\hcsbottomrule
\end{tabular}
\end{table}

\paragraph{Use of AI\@.} The mathematics, Lean library, scripts, figures, and text were generated and checked by AI systems.
No human mathematician has yet refereed the proof.
Before journal submission, a named human author must verify the seven cited theorems in \texttt{Atomic\penalty5000{}Literature\penalty5000{}Hyp} and check Bajnok's $2018$ print edition and errata.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{blocks_le_2102}{1{,}590{,}436}{%
  \ifstrequal{#1}{blocks_le_500}{81{,}406}{%
  \ifstrequal{#1}{box1_fake_n}{808}{%
  \ifstrequal{#1}{box_k4_count}{2180}{%
  \ifstrequal{#1}{box_k4_max}{2184}{%
  \ifstrequal{#1}{box_kprime_count}{314}{%
  \ifstrequal{#1}{box_kprime_max}{318}{%
  \ifstrequal{#1}{box_prime_pairs}{8478}{%
  \ifstrequal{#1}{box_q_17_109_count}{23}{%
  \ifstrequal{#1}{box_q_5_13_count}{4}{%
  \ifstrequal{#1}{box_q_max}{109}{%
  \ifstrequal{#1}{box_q_prime_count}{27}{%
  \ifstrequal{#1}{box_total_pairs}{10{,}658}{%
  \ifstrequal{#1}{brute_limit}{10{,}000{,}000}{%
  \ifstrequal{#1}{brute_total_pairs}{43{,}575{,}028{,}620{,}490}{%
  \ifstrequal{#1}{comps_le_2102}{1784}{%
  \ifstrequal{#1}{comps_le_500}{404}{%
  \ifstrequal{#1}{corp1_h_ex}{62}{%
  \ifstrequal{#1}{corp1_k_ex}{124}{%
  \ifstrequal{#1}{corp1_lhs_ex}{15}{%
  \ifstrequal{#1}{cube_prod}{1728}{%
  \ifstrequal{#1}{cube_root}{12}{%
  \ifstrequal{#1}{four_pow_5}{1024}{%
  \ifstrequal{#1}{lean_external_artifacts}{0}{%
  \ifstrequal{#1}{lean_main_proved}{7}{%
  \ifstrequal{#1}{lean_main_ratio}{7 of 7}{%
  \ifstrequal{#1}{lean_main_total}{7}{%
  \ifstrequal{#1}{lean_public_theorems}{385}{%
  \ifstrequal{#1}{lean_source_files}{30}{%
  \ifstrequal{#1}{lean_std_axiom_theorems}{377}{%
  \ifstrequal{#1}{lean_zero_axiom_theorems}{8}{%
  \ifstrequal{#1}{lk_12}{60}{%
  \ifstrequal{#1}{lk_14}{59}{%
  \ifstrequal{#1}{lk_7}{18}{%
  \ifstrequal{#1}{max_lk}{110}{%
  \ifstrequal{#1}{n_30_1}{-13}{%
  \ifstrequal{#1}{n_8_0}{-5}{%
  \ifstrequal{#1}{nu_4_3}{5}{%
  \ifstrequal{#1}{nu_4_5}{12}{%
  \ifstrequal{#1}{primorial_13}{30{,}030}{%
  \ifstrequal{#1}{primorial_7}{210}{%
  \ifstrequal{#1}{shorey_den}{56}{%
  \ifstrequal{#1}{shorey_num}{47}{%
  \ifstrequal{#1}{span24_B}{13}{%
  \ifstrequal{#1}{span24_H}{18}{%
  \ifstrequal{#1}{span24_nplus}{7}{%
  \ifstrequal{#1}{span24_rhs_signed}{47}{%
  \ifstrequal{#1}{span24_rhs_trunc}{50}{%
  \ifstrequal{#1}{span24_two_k}{48}{%
  \ifstrequal{#1}{span24_u}{6}{%
  \ifstrequal{#1}{square_prod}{25{,}401{,}600}{%
  \ifstrequal{#1}{square_root}{5040}{%
  \ifstrequal{#1}{step2_upper}{11{,}400{,}000}{%
  \ifstrequal{#1}{step4_dusart_denom}{5625}{%
  \ifstrequal{#1}{step4_e_bound}{157}{%
  \ifstrequal{#1}{step4_max_g}{148}{%
  \ifstrequal{#1}{step4_min_p}{370{,}261}{%
  \ifstrequal{#1}{step4_p_limit}{3{,}800{,}000}{%
  \ifstrequal{#1}{step4_slope_g}{158}{%
  \ifstrequal{#1}{step4_slope_half}{79}{%
  \ifstrequal{#1}{step4_two_e}{314}{%
  \ifstrequal{#1}{step5_argmax_k}{11}{%
  \ifstrequal{#1}{step5_max_a}{1904}{%
  \ifstrequal{#1}{step5_max_b}{2102}{%
  \ifstrequal{#1}{tail_E}{32}{%
  \ifstrequal{#1}{tail_R}{2047}{%
  \ifstrequal{#1}{tail_delta_den}{1001}{%
  \ifstrequal{#1}{tail_delta_num}{192}{%
  \ifstrequal{#1}{v0_3_ell5}{19}{%
  \ifstrequal{#1}{v1_15_ell4}{1590}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{blocks_le_500}{eighty-one thousand four hundred six}{%
  \ifstrequal{#1}{box1_fake_n}{eight hundred eight}{%
  \ifstrequal{#1}{box_k4_count}{two thousand one hundred eighty}{%
  \ifstrequal{#1}{box_k4_max}{two thousand one hundred eighty-four}{%
  \ifstrequal{#1}{box_kprime_count}{three hundred fourteen}{%
  \ifstrequal{#1}{box_kprime_max}{three hundred eighteen}{%
  \ifstrequal{#1}{box_prime_pairs}{eight thousand four hundred seventy-eight}{%
  \ifstrequal{#1}{box_q_17_109_count}{twenty-three}{%
  \ifstrequal{#1}{box_q_5_13_count}{four}{%
  \ifstrequal{#1}{box_q_max}{one hundred nine}{%
  \ifstrequal{#1}{box_q_prime_count}{twenty-seven}{%
  \ifstrequal{#1}{box_total_pairs}{ten thousand six hundred fifty-eight}{%
  \ifstrequal{#1}{comps_le_2102}{one thousand seven hundred eighty-four}{%
  \ifstrequal{#1}{comps_le_500}{four hundred four}{%
  \ifstrequal{#1}{corp1_h_ex}{sixty-two}{%
  \ifstrequal{#1}{corp1_k_ex}{one hundred twenty-four}{%
  \ifstrequal{#1}{corp1_lhs_ex}{fifteen}{%
  \ifstrequal{#1}{cube_prod}{one thousand seven hundred twenty-eight}{%
  \ifstrequal{#1}{cube_root}{twelve}{%
  \ifstrequal{#1}{four_pow_5}{one thousand twenty-four}{%
  \ifstrequal{#1}{lean_external_artifacts}{zero}{%
  \ifstrequal{#1}{lean_main_proved}{seven}{%
  \ifstrequal{#1}{lean_main_total}{seven}{%
  \ifstrequal{#1}{lean_public_theorems}{three hundred eighty-five}{%
  \ifstrequal{#1}{lean_source_files}{thirty}{%
  \ifstrequal{#1}{lean_std_axiom_theorems}{three hundred seventy-seven}{%
  \ifstrequal{#1}{lean_zero_axiom_theorems}{eight}{%
  \ifstrequal{#1}{lk_12}{sixty}{%
  \ifstrequal{#1}{lk_14}{fifty-nine}{%
  \ifstrequal{#1}{lk_7}{eighteen}{%
  \ifstrequal{#1}{max_lk}{one hundred ten}{%
  \ifstrequal{#1}{n_30_1}{minus thirteen}{%
  \ifstrequal{#1}{n_8_0}{minus five}{%
  \ifstrequal{#1}{nu_4_3}{five}{%
  \ifstrequal{#1}{nu_4_5}{twelve}{%
  \ifstrequal{#1}{primorial_13}{thirty thousand thirty}{%
  \ifstrequal{#1}{primorial_7}{two hundred ten}{%
  \ifstrequal{#1}{shorey_den}{fifty-six}{%
  \ifstrequal{#1}{shorey_num}{forty-seven}{%
  \ifstrequal{#1}{span24_B}{thirteen}{%
  \ifstrequal{#1}{span24_H}{eighteen}{%
  \ifstrequal{#1}{span24_nplus}{seven}{%
  \ifstrequal{#1}{span24_rhs_signed}{forty-seven}{%
  \ifstrequal{#1}{span24_rhs_trunc}{fifty}{%
  \ifstrequal{#1}{span24_two_k}{forty-eight}{%
  \ifstrequal{#1}{span24_u}{six}{%
  \ifstrequal{#1}{square_root}{five thousand forty}{%
  \ifstrequal{#1}{step4_dusart_denom}{five thousand six hundred twenty-five}{%
  \ifstrequal{#1}{step4_e_bound}{one hundred fifty-seven}{%
  \ifstrequal{#1}{step4_max_g}{one hundred forty-eight}{%
  \ifstrequal{#1}{step4_min_p}{three hundred seventy thousand two hundred sixty-one}{%
  \ifstrequal{#1}{step4_slope_g}{one hundred fifty-eight}{%
  \ifstrequal{#1}{step4_slope_half}{seventy-nine}{%
  \ifstrequal{#1}{step4_two_e}{three hundred fourteen}{%
  \ifstrequal{#1}{step5_argmax_k}{eleven}{%
  \ifstrequal{#1}{step5_max_a}{one thousand nine hundred four}{%
  \ifstrequal{#1}{step5_max_b}{two thousand one hundred two}{%
  \ifstrequal{#1}{tail_E}{thirty-two}{%
  \ifstrequal{#1}{tail_R}{two thousand forty-seven}{%
  \ifstrequal{#1}{tail_delta_den}{one thousand one}{%
  \ifstrequal{#1}{tail_delta_num}{one hundred ninety-two}{%
  \ifstrequal{#1}{v0_3_ell5}{nineteen}{%
  \ifstrequal{#1}{v1_15_ell4}{one thousand five hundred ninety}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{lean_main_ratio}{7 of 7}{%
  \textbf{[MISSING RATIO: #1]}}%
}
\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{box_table_q4}{%
$q = 4$ & $5 \le k \le 5$ & $1$ & packing on $2$ primes & \texttt{no\_rough\_deleted\_power\_span\_5} \\
$q = 4$ & $6 \le k \le 6$ & $1$ & active-set count & \texttt{lemmaX\_infeasible\_four\_6} \\
$q = 4$ & $7 \le k \le 7$ & $1$ & active-set count & \texttt{lemmaX\_infeasible\_ge\_four\_7} \\
$q = 4$ & $8 \le k \le 8$ & $1$ & residue sieve & \texttt{lemmaX\_infeasible\_four\_8} \\
$q = 4$ & $9 \le k \le 25$ & $17$ & certificate & \texttt{lemmaX\_infeasible\_ge\_four\_9\_to\_25} \\
$q = 4$ & $26 \le k \le 85$ & $60$ & certificate & \texttt{lemmaX\_infeasible\_four\_26\_to\_85} \\
$q = 4$ & $86 \le k \le 1307$ & $1222$ & Corollary P1 & \texttt{corP1\_excludes\_four\_86\_to\_1307} \\
$q = 4$ & $1308 \le k \le 2184$ & $877$ & Lemma C4 & \texttt{corC4\_excludes\_four\_1308\_to\_2184} \\
  }{%
  \ifstrequal{#1}{box_table_qp}{%
$5 \le q \le 109$ & $5 \le k \le 5$ & $27$ & packing on $2$ primes & \texttt{no\_rough\_deleted\_power\_span\_5} \\
$5 \le q \le 109$ & $6 \le k \le 6$ & $27$ & residue sieve & \texttt{lemmaX\_infeasible\_primes\_6} \\
$5 \le q \le 109$ & $7 \le k \le 7$ & $27$ & active-set count & \texttt{lemmaX\_infeasible\_ge\_four\_7} \\
$5 \le q \le 13$ & $8 \le k \le 8$ & $4$ & residue sieve & \texttt{lemmaX\_infeasible\_primes\_5\_to\_13\_8} \\
$17 \le q \le 109$ & $8 \le k \le 8$ & $23$ & certificate & \texttt{lemmaX\_infeasible\_primes\_17\_to\_109\_8} \\
$5 \le q \le 109$ & $9 \le k \le 25$ & $459$ & certificate & \texttt{lemmaX\_infeasible\_ge\_four\_9\_to\_25} \\
$5 \le q \le 109$ & $26 \le k \le 318$ & $7911$ & Corollary P1 & \texttt{corP1\_excludes\_all\_primes\_26\_to\_318} \\
  }{%
  \ifstrequal{#1}{nu_table}{%
$4$ & $1$ & $2$ & $3$ & $5$ & $8$ & $12$ & $20$ & $32$ & $51$ & $80$ & $128$ \\
$5$ & $1$ & $2$ & $3$ & $4$ & $7$ & $10$ & $16$ & $24$ & $35$ & $53$ & $79$ \\
$7$ & $1$ & $2$ & $3$ & $4$ & $6$ & $9$ & $12$ & $17$ & $24$ & $34$ & $46$ \\
$11$ & $1$ & $2$ & $3$ & $4$ & $6$ & $8$ & $10$ & $13$ & $17$ & $22$ & $28$ \\
$13$ & $1$ & $2$ & $3$ & $4$ & $6$ & $7$ & $10$ & $13$ & $16$ & $20$ & $25$ \\
$109$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $8$ & $9$ & $11$ & $12$ & $14$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}}%
}

%% file: main.bbl
\begin{thebibliography}{99}

\bibitem{bajnok2017} B.~Bajnok, \emph{Additive Combinatorics: A Menu of Research
  Problems}, preprint, \href{https://arxiv.org/abs/1705.07444v2}{arXiv:1705.07444v2} (2017).

\bibitem{bennett2004} M.~A.~Bennett, Products of consecutive integers, \emph{Bull.\
  London Math.\ Soc.} \textbf{36} (2004), 683--694.

\bibitem{bravoruiztrujillo2012} J.~J.~Bravo, D.~F.~Ruiz and C.~A.~Trujillo, Cardinality
  of sets associated to $B_3$ and $B_4$ sets, \emph{Rev.\ Colombiana Mat.} \textbf{46}
  (2012), 27--37.

\bibitem{dusart2010} P.~Dusart, Estimates of some functions over primes without R.H.,
  preprint, \href{https://arxiv.org/abs/1002.0442}{arXiv:1002.0442} (2010).

\bibitem{erdos1955} P.~Erd\H{o}s, On the product of consecutive integers III,
  \emph{Nederl.\ Akad.\ Wetensch.\ Proc.\ Ser.~A} \textbf{58} = \emph{Indag.\ Math.}
  \textbf{17} (1955), 85--90.

\bibitem{erdosselfridge1975} P.~Erd\H{o}s and J.~L.~Selfridge, The product of
  consecutive integers is never a power, \emph{Illinois J.\ Math.} \textbf{19} (1975),
  292--301.

\bibitem{hanrotsaradhashorey2001} G.~Hanrot, N.~Saradha and T.~N.~Shorey, Almost perfect
  powers in consecutive integers, \emph{Acta Arith.} \textbf{99} (2001), 13--25.

\bibitem{heathbrown2002} D.~R.~Heath-Brown, Lectures on sieves, preprint (2002),
  \href{https://arxiv.org/abs/math/0209360}{arXiv:math/0209360}.

\bibitem{mukhopadhyayshorey2004} A.~Mukhopadhyay and T.~N.~Shorey, Square free part of
  products of consecutive integers, \emph{Publ.\ Math.\ Debrecen} \textbf{64} (2004),
  79--99.

\bibitem{oeisA036691} OEIS Foundation Inc., Entry A036691, Compositorial numbers,
  \emph{The On-Line Encyclopedia of Integer Sequences}, \url{https://oeis.org/A036691}.

\bibitem{pratt2025} K.~Pratt, Cubes from products of terms in progression with one term
  missing, preprint, \href{https://arxiv.org/abs/2512.17821}{arXiv:2512.17821} (2025).

\bibitem{saradha1997} N.~Saradha, On perfect powers in products with terms from
  arithmetic progressions, \emph{Acta Arith.} \textbf{82} (1997), 147--172.

\bibitem{saradhashorey2001} N.~Saradha and T.~N.~Shorey, Almost perfect powers in
  arithmetic progression, \emph{Acta Arith.} \textbf{99} (2001), 363--388.

\bibitem{saradhashorey2003b} N.~Saradha and T.~N.~Shorey, Almost squares and
  factorisations in consecutive integers, \emph{Compos.\ Math.} \textbf{138} (2003),
  113--124.

\bibitem{saradhashorey2008} N.~Saradha and T.~N.~Shorey, Almost perfect powers in
  consecutive integers (II), \emph{Indag.\ Math.\ (N.S.)} \textbf{19} (2008), 649--658.

\bibitem{shorey1987} T.~N.~Shorey, Perfect powers in products of integers from a block
  of consecutive integers, \emph{Acta Arith.} \textbf{49} (1987), 71--79.

\end{thebibliography}
